\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Locally symmetric fake quadric fourfolds},
 pdfauthor={Nuno Filipe Cardoso},pdfsubject={Construction and geometry of locally symmetric fake quadric fourfolds},
 pdfkeywords={Fake compact Hermitian symmetric space, fake quadric, arithmetic lattice, locally symmetric variety, Shimura variety, totally geodesic surface}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[subsection]
\renewcommand{\thetheorem}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]

\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{remark}

\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}

\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\PU}{\operatorname{PU}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\rk}{\operatorname{rk}}

\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{equation}}
\newcommand{\F}{\mathbf F}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\Trd}{\operatorname{Trd}}

\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\Nm}{\operatorname{N}}

\newcommand{\paperrevision}{08}
\title{Locally symmetric fake quadric fourfolds}
\author{Nuno Filipe Cardoso\ifdefined\paperreview\\[2pt]{\small Revision \paperrevision}\fi}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
\looseness=-1
We construct the first locally symmetric fake quadric fourfolds,
three pairwise nonbiholomorphic compact quotients of the bounded
symmetric domain of \(\SU(2,2)\). Each has Euler characteristic
six, the least possible for a smooth compact quotient of the domain.
The construction uses two unitary involutions on one division
algebra over \(\Q(\sqrt{-7})\).
Their integral cohomology rings modulo torsion are isomorphic to
that of the smooth quadric \(Q^4\). Two of the fourfolds share a
connected \'etale double cover. Each of these two fourfolds contains
five totally geodesic fake quadric surfaces meeting pairwise
transversely at the same two points. A single arrangement on the
cover maps isomorphically onto the two arrangements, giving a common
\'etale neighborhood and isomorphic formal completions. The third fourfold
contains two such surfaces meeting transversely at two points.
We compute the automorphism groups, construct models over \(\Q\)
with good reduction at \(5\), and determine the Galois action on
the primitive middle class.
\end{abstract}
\pagestyle{plain}
\setcounter{tocdepth}{1}
\begingroup
\normalsize
\setstretch{1.035}
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}\label{sec:introduction}

The two rulings on a smooth quadric surface give its two classes
in middle degree. Its noncompact dual is the bidisk, and many
smooth compact bidisk quotients have the same Betti numbers as
the quadric. The same two families of middle-dimensional planes
occur on the four-dimensional quadric \(Q^4\simeq\Gr(2,4)\).
The two-planes containing a fixed line form one projective plane,
and those contained in a fixed hyperplane form another. Their
classes again form a basis in middle degree. If \(\C^4\) is given a
Hermitian form of signature \((2,2)\), the positive two-planes
form the noncompact dual
\[
 D=\SU(2,2)/S(\mathrm U(2)\times\mathrm U(2)).
\]
On a smooth compact quotient by a lattice in \(\Aut(D)^0\),
the invariant forms from \(Q^4\) give six independent
cohomology classes. Can they account for the whole cohomology?
And can one see the middle classes in the geometry of the
quotient?

\subsection{From the bidisk to the quadric domain}

For \(m\geq1\), we call a smooth compact quotient of the
noncompact dual of \(Q^m\) a \emph{locally symmetric fake
quadric} if it has the rational Betti numbers of \(Q^m\).
Here the uniformizing group is a torsion-free cocompact lattice
of holomorphic automorphisms. We work over \(\C\) unless a
field is specified.

For a fake projective plane, ampleness of the canonical bundle
and the equality \(c_1^2=3c_2\) give ball uniformization by
Yau's theorem~\cite{Yau77}. In this paper \(D\)-uniformization
is a hypothesis on the fourfolds.

With the lattice in the identity component, the only possible
dimensions are two and four. In dimension one a compact disk
quotient has genus at least two. For \(m\geq3\) the quadric
domain is irreducible of real rank two, so its lattices are
arithmetic by Margulis's theorem~\cite[Chapter~IX]{Margulis}.
The group has type \(B_{(m+1)/2}\) for odd \(m\) and
\(D_{(m+2)/2}\) for even \(m\). Prasad and Yeung's
nonexistence theorem~\cite[Theorem~1]{PYnonexistence} excludes
these types, with the exception \(D_3\simeq A_3\) at \(m=4\).

In dimension two there are both reducible and irreducible
examples. Bauer, Catanese and Grunewald constructed seventeen
families of surfaces of general type isogenous to a product
with \(p_g=q=0\)~\cite{BCGfakequadrics}. Linowitz,
Stover and Voight studied the commensurability classes of
the irreducible examples~\cite{LSVfakequadrics}. In dimension
four the exception \(D_3\simeq A_3\) gives a unitary description
of the domain. Prasad and Yeung studied the type \(A_3\) case
and described a short list of arithmetic candidates, leaving the
existence of locally symmetric fake quadric fourfolds open~\cite{PYA3}.
The branch with compact dual
\(\PP^3\) is excluded by the sign of the Euler characteristic
in odd complex dimension~\cite[p.~380]{PY}.

We use the division algebra of degree four over
\(\Q(\sqrt{-7})\) ramified above \(2\). For real signature
\((2,2)\), global reciprocity forces an odd number of nonsplit
finite primes at which the unitary group fails to be quasi-split.
In particular, the sets \(\varnothing\) and \(\{3,7\}\) considered
for the degree-four algebra by Prasad and Yeung~\cite{PYA3}
cannot occur with this signature
(Lemma~\ref{lem:unitary-parity}). We construct two involutions
on the algebra with nonsplit form at just \(7\) and just \(3\),
respectively.

\subsection{Three fourfolds and a common cover}

\linkintroto{thm:construction}
\begin{introtheorem}[Construction]\label{thm:construction}
There exist three pairwise nonbiholomorphic locally symmetric
fake quadric fourfolds \(X_7,X'_7,X_3\). Their uniformizing
lattices lie in \(\PU(2,2)\). The fourfolds \(X_7\) and \(X'_7\)
share a connected \'etale double cover \(Y\), and \(X_3\) is
commensurable with neither of them. All three have Euler
characteristic six, the least Euler characteristic of a smooth
compact quotient of \(D\).
\end{introtheorem}

Two quotients are commensurable if they have a common finite
\'etale cover. The subscript \(7\) or \(3\) records the nonsplit
finite prime where the corresponding unitary group fails
to be quasi-split. The rest of the construction begins at
the same place for both involutions. Reduction in the
dyadic division algebra gives a cyclic group of order
fifteen. We keep the subgroup of order three in one case
and the subgroup of order five in the other. The local
Hermitian forms then exclude the torsion that the dyadic
condition alone would allow.

For \(X_7\) the reduced-norm sign defines the double cover
\(Y\). A commuting involution on \(Y\) comes from a
division-algebra element of square \(\alpha\), where
\(\alpha\) has valuation one at the chosen dyadic place.
Its product with the deck involution is free and gives
\(X'_7\). The same dyadic valuation distinguishes the
two lattices. The levels give surjections
\[
 H_1(X_7,\Z)\twoheadrightarrow C_6,\qquad
 H_1(X'_7,\Z)\twoheadrightarrow C_6,\qquad
 H_1(X_3,\Z)\twoheadrightarrow C_5 .
\]
Here \(C_d\) denotes the cyclic group of order \(d\). The first
two surjections give the same cyclic \'etale cover \(Z\) of degree
six, with both maps factoring through \(Y\)
(Proposition~\ref{prop:homology-quotients}).

\subsection{Cohomology and the fixed surfaces}

The cohomology follows from the exterior-square
representation attached to the Shimura datum. Purity
compares its six pairwise weights and forces the odd
cohomology to vanish. Since the Euler characteristic is
six, the invariant classes from the quadric then account
for all the cohomology. The tautological bundles recover
the two middle classes integrally.

\linkintroto{thm:cohomology-intro}
\begin{introtheorem}[Integral classes]\label{thm:cohomology-intro}
On each \(X=X_7,X'_7,X_3\) there is an ample line bundle \(A\)
with \(A^{\otimes4}\simeq K_X\) and
\(\int_X c_1(A)^4=2\). The integral cohomology ring of \(X\)
modulo torsion is isomorphic, as a graded ring, to that of
\(Q^4\). The two generators in middle degree are algebraic.
\end{introtheorem}

The finite actions in \S\ref{sec:automorphisms} are given by
residue and determinant characters. They let us find cycles
on the fourfolds geometrically. An element preserving two
orthogonal Hermitian spaces of signature \((1,1)\) fixes a
bidisk of positive planes. We determine the fixed surfaces
on the quotient by combining this local description with
Lefschetz numbers and the middle intersection form.

\linkintroto{thm:surfaces-intro}
\begin{introtheorem}[Configurations of fake quadric surfaces]
\label{thm:surfaces-intro}
\leavevmode
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item Each of \(X_7\) and \(X'_7\) contains an arrangement of
five mutually isomorphic smooth totally geodesic fake quadric
surfaces. In each arrangement, every pair of distinct surfaces
meets transversely at the same two points. A single arrangement
on the common double cover \(Y\) maps isomorphically onto each
of the two arrangements. The fourfolds have a common \'etale
neighborhood along these arrangements, and their formal
completions along them are isomorphic.
\item The fourfold \(X_3\) contains two smooth totally geodesic
fake quadric surfaces \(S_3\) and \(S_4\) that meet transversely
at two points.
\item Every surface in these configurations is an irreducible
arithmetic bidisk quotient and represents \(c_1(A)^2\) in the
integral cohomology of its ambient fourfold modulo torsion.
The invariant trace field is \(\Q(\sqrt2)\) for the surfaces
in \textup{(i)}, \(\Q(\sqrt{21})\) for \(S_3\), and
\(\Q(\sqrt7)\) for \(S_4\).
\end{enumerate}
\end{introtheorem}

We identify the three surface commensurability classes in the
tables of Linowitz, Stover and Voight
(Proposition~\ref{prop:surface-quaternion-types}).
In \S\ref{sec:rational-models} we construct models over \(\Q\)
with good reduction at \(5\). We also determine the Galois
action on the middle cohomology. It fixes the square of the
polarization and acts on the orthogonal line through the
quadratic character of \(\Q(\sqrt{-7})/\Q\).
Appendix~\ref{app:tower} shows that a connected finite \'etale
congruence cover of \(X_7\) with unchanged dyadic level has
second Betti number and Picard number one. In particular, the
common double cover \(Y\) has \(h^{4,0}(Y)=1\).

\section{The domain and its compact dual}\label{sec:preliminaries}

The positive-plane realization gives a compact dual with two middle
Schubert classes. We recall their pairing, then use proportionality
to find the first Euler characteristic that a smooth compact quotient
can have.

\subsection{Positive planes and the matrix ball}

Equip \(V=\C^4\) with the Hermitian form
\[
 \langle v,w\rangle
 =v_1\overline w_1+v_2\overline w_2-v_3\overline w_3-v_4\overline w_4.
\]
The space of positive two-planes in \(V\) is the Hermitian symmetric
domain
\[
 D=\SU(2,2)/S(\mathrm U(2)\times\mathrm U(2)).
\]
Projection to the first two coordinates is an isomorphism on every
positive plane. Writing the plane as a graph therefore identifies
\(D\) with \(\{Z\in M_2(\C):I_2-Z^*Z>0\}\). In particular, \(D\)
has complex dimension four and is contractible. Its real rank is two.
The identity component of its holomorphic automorphism group is
\(G=\PU(2,2)\). Transpose on the matrix ball represents the other
component and extends to Grassmannian duality.

The compact dual is the Grassmannian \(\Gr(2,4)\). Under the
Pl\"ucker embedding it is the smooth quadric
\[
 Q^4=\{p_{12}p_{34}-p_{13}p_{24}+p_{14}p_{23}=0\}\subset\PP^5.
\]

\subsection{The two middle classes}

Let \(H\in H^2(Q^4,\Z)\) be the hyperplane class. The maximal linear
subspaces of \(Q^4\) are planes in two families. Write \(e_+,e_-\)
for their classes. Schubert calculus gives
\begin{equation}\label{eq:quadricring}
 H^2=e_++e_-,\qquad
 e_+^2=e_-^2=[\mathrm{pt}],\qquad e_+e_-=0.
\end{equation}
Indeed, the two families correspond to the two-planes in \(\C^4\)
containing a given line or lying in a given hyperplane. Two general
lines span a unique two-plane, and two general hyperplanes meet in
a unique two-plane. For the mixed intersection the given line is
outside the general hyperplane. The first relation is the degree-two
Schubert relation.

The Schubert cells have complex dimensions \(0,1,2,2,3,4\). Hence
\[
 (b_0,b_1,\ldots,b_8)(Q^4)=(1,0,1,0,2,0,1,0,1),
 \qquad \chi_{\mathrm{top}}(Q^4)=6.
\]
The primitive middle line is spanned by \(e_+-e_-\). The Euler sequence
on \(\PP^5\) and the normal sequence of the quadric give
\[
 c(T_{Q^4})=\frac{(1+H)^6}{1+2H}
           =1+4H+7H^2+6H^3+3H^4.
\]
Hirzebruch proportionality compares the resulting characteristic
numbers with those of compact quotients of \(D\)
\cite{KobayashiOno90}. We will use the two Schubert classes to recover
the middle intersection pairing on the fourfolds.

\subsection{Compact quotients, covers and biholomorphisms}
\label{subsec:quotient-isomorphisms}

The invariant metric on \(D\) is complete and nonpositively curved.
Every finite group of isometries fixes a point by the Cartan fixed
point theorem, and the stabilizer of a point in a discrete group is
finite. Thus a discrete subgroup of \(\Aut(D)\) acts freely exactly
when it is torsion-free. For a torsion-free cocompact lattice
\(\Gamma\) write \(X=\Gamma\backslash D\). The quotient is smooth
and compact. The invariant K\"ahler--Einstein metric has negative
Ricci curvature, so \(K_X\) is ample and \(X\) is projective.

A finite-index subgroup \(\Gamma'\subset\Gamma\) gives an \'etale
cover of degree \([\Gamma:\Gamma']\), under which the topological
and holomorphic Euler characteristics multiply by the degree.
For an effective lattice \(N\) possibly with torsion, write
\(e_{\mathrm{orb}}(N)\) for the Euler characteristic of a torsion-free
finite-index quotient divided by its index. This definition is
independent of the subgroup by multiplicativity. We write
\(\bar\Gamma\) for the projective image when the group is given in
a linear representation.

\begin{corollary}\label{cor:minimum-smooth}
Every quotient of \(D\) by a torsion-free cocompact lattice has
positive Euler characteristic divisible by six.
\end{corollary}

\begin{proof}
For \(\Gamma\subset G\), proportionality in complex dimension four
expresses both Euler characteristics as the corresponding
invariants of \(Q^4\) multiplied by the same positive
volume ratio. Since \(\chi_{\mathrm{top}}(Q^4)=6\) and
\(\chi(\mathcal O_{Q^4})=1\), this gives
\(\chi_{\mathrm{top}}(X)=6\chi(\mathcal O_X)>0\). For arbitrary
\(\Gamma\subset\Aut(D)\), apply this identity to
\((\Gamma\cap G)\backslash D\) and divide both sides by
\([\Gamma:\Gamma\cap G]\).
\end{proof}

\begin{lemma}\label{lem:quotientnormalizer}
Let \(\Gamma_1,\Gamma_2\subset\Aut(D)\) be torsion-free cocompact
lattices. Every biholomorphism \(\Gamma_1\backslash D\to
\Gamma_2\backslash D\) lifts to an element \(g\in\Aut(D)\) satisfying
\(g\Gamma_1g^{-1}=\Gamma_2\). In particular,
\[
 \Aut(\Gamma_1\backslash D)=N_{\Aut(D)}(\Gamma_1)/\Gamma_1.
\]
\end{lemma}

\begin{proof}
The domain \(D\) is the universal cover. Lifting a biholomorphism
and its inverse gives mutually inverse maps up to deck transformations.
Conjugation by a lift identifies the deck groups, and two lifts
differ by a deck transformation.
\end{proof}

We will use the following descent observation. Suppose \(G_1,G_2\)
are connected algebraic groups over \(\Q\). A real algebraic
isomorphism between them taking a Zariski-dense subset of \(G_1(\Q)\)
into \(G_2(\Q)\) is defined over \(\Q\). Its graph is the Zariski
closure of rational points, so it is defined over \(\Q\). Indeed,
on an affine embedding its equations in each bounded degree are
the solutions of linear equations with rational coefficients. The
projection of the graph to \(G_1\) is an isomorphism after extension
to \(\R\), hence already over \(\Q\).

\section{One division algebra and two unitary forms}
\label{sec:arithmetic-datum}

We use a division algebra to obtain cocompact lattices. Two unitary
involutions on the same algebra give the real group \(\SU(2,2)\),
but have different local forms. In the first case a nonsplit
quadratic reduction at \(7\) will exclude involutions from the first
kernel. In the second, a radical line at \(3\) will exclude elements
of order five from the other kernel.

\subsection{The cyclic algebra}

Put
\[
 \ell=\Q(\delta),\quad \delta^2=-7,\qquad
 \beta=(1+\delta)/2,\qquad \alpha=\beta/\bar\beta,\qquad
 L=\ell(\zeta),\quad \zeta=\zeta_5.
\]
A bar denotes complex conjugation. The extension \(L/\ell\) is cyclic
of degree four. With \(\sigma(\zeta)=\zeta^2\), form the cyclic algebra
\[
 B=(L/\ell,\sigma,\alpha)
 =L\oplus Lj\oplus Lj^2\oplus Lj^3,\qquad
 jx=\sigma(x)j,\quad j^4=\alpha.
\]
The two places of \(\ell\) above \(2\) are \(w=(\beta)\) and
\(\bar w=(\bar\beta)\).

\begin{lemma}\label{lem:division-algebra}
The algebra \(B\) is a central division algebra of degree four over
\(\ell\). Its only nonzero local invariants are \(1/4\) at \(w\) and
\(-1/4\) at \(\bar w\).
\end{lemma}

\begin{proof}
The valuations of \(\alpha\) at \(w,\bar w\) are \(1,-1\), since
\(\beta\bar\beta=2\). At these places \(L/\ell\) is unramified of
degree four with Frobenius \(\sigma\). This gives the two invariants
by the cyclic-algebra formula. At a finite place away from \(2,5\),
\(\alpha\) is a unit in an unramified extension's norm group.
At \(5\), the extension \(\ell_5/\Q_5\) is unramified quadratic and
\(L_5/\ell_5\) is totally tamely ramified of degree four. The residue
of \(\alpha\) has norm one from \(\F_{25}\) to \(\F_5\), so it lies
in the fourth-power subgroup of \(\F_{25}^\times\).
The tame norm criterion then makes \(\alpha\) a norm at \(5\).
There are no archimedean invariants. The invariant of order four
at \(w\) forces the index of \(B\) to be four.
\end{proof}

\subsection{The involution with nonsplit form at seven}
\label{subsec:integral-seven}

The assignments \(\tau_0(x)=\bar x\) for \(x\in L\) and
\(\tau_0(j)=j^{-1}\) define an involution of the second kind, since
conjugation commutes with \(\sigma\) and \(\bar\alpha=\alpha^{-1}\).
Set
\[
 \varphi=1+\zeta+\zeta^{-1}=(1+\sqrt5)/2,\qquad
 \tau_7=\operatorname{Int}(\varphi)\circ\tau_0,\qquad
 \mathbf G_7=\operatorname{SU}(B,\tau_7),\quad
 \mathbf U_7=\operatorname{U}(B,\tau_7).
\]
The element \(\varphi\) is fixed by \(\tau_0\), and
\begin{equation}\label{eq:phi-identities}
 \sigma(\varphi)=-\varphi^{-1},\qquad
 \sigma^2(\varphi)=\varphi,\qquad \operatorname{Nrd}(\varphi)=1 .
\end{equation}
Hence \(\tau_7\) is unitary. Over the real place, represent \(L\)
diagonally and \(j\) by a cyclic shift. Since \(|\alpha|=1\),
\(\tau_0\) becomes conjugate transpose. The matrix of the Hermitian
form for \(\tau_7\) is \(\varphi^{-1}\), with two positive and two
negative eigenvalues.

We specify full unitary lattice stabilizers \(K_{7,p}\) and write
\(P_{7,p}=K_{7,p}\cap\mathbf G_7(\Q_p)\). The torsion test will use
the nonsplit reduction at \(7\). The volume calculation also
requires a self-dual lattice at \(5\), where the cyclic field
extension is ramified.

\subsubsection{The ramified prime \(7\).}
Put \(E=\Q_7(\delta)\). The cyclic maximal order at \(7\) is
\[
 R_7=\OO_{L_7}\oplus\OO_{L_7}j
          \oplus\OO_{L_7}j^2\oplus\OO_{L_7}j^3 .
\]
Both involutions preserve it. Reduction modulo \(\delta\) identifies
it with \(\operatorname{End}_{\F_7}(k)\), where \(k=\F_{7^4}\):
\(\alpha\) reduces to \(1\) and \(j\) acts by Frobenius. The reduced
involution \(\tau_0\) is adjoint to the symmetric form
\[
 b(x,y)=\operatorname{Tr}_{k/\F_7}\bigl(x\sigma^2(y)\bigr).
\]
Multiplication by \(a\in k\) has adjoint multiplication by
\(\sigma^2(a)\), and Frobenius has adjoint \(\sigma^{-1}\).
These operators generate the matrix algebra. The Gram matrix in
the basis \(1,\zeta,\zeta^2,\zeta^3\) is \(5I_4-J_4\), with \(J_4\)
the all-ones matrix. Its determinant is \(125\equiv6\pmod 7\).
Twisting by \(\varphi\) multiplies the determinant by
\(N_{L/\ell}(\varphi^{-1})=1\), so the reduced quadratic space
\(q^-\) is nonsplit.

An involution stabilizing a maximal matrix order is adjoint to a
modular Hermitian lattice. At an odd ramified prime the reduction
is symmetric for even modularity exponent and alternating for odd
exponent. The symmetric reduction above permits a rescaling to a
unimodular lattice \(M_7\), whose Hermitian space has Witt index one
\cite{Jacobowitz}. Take \(K_{7,7}=\operatorname{U}(M_7)\). Its
special-unitary parahoric has reductive quotient
\(\operatorname{SO}_4^-(\F_7)\).

\subsubsection{The prime \(5\).}
Put \(E=\ell_5\), \(K=L_5\) and \(\lambda_5=\zeta-1\). Choose
\(t_5\in\OO_E^\times\) with \(t_5^4=\alpha\) and
\(t_5\equiv\bar\beta\bmod 5\). This root exists by Hensel's lemma,
since \(\bar\beta^4\equiv\alpha\bmod 5\). Then
\(u_5=t_5\bar t_5\equiv2\bmod 5\) and \(u_5^2=-1\).
The split algebra \(B_5\) acts on \(K\) with \(L_5\) acting by
multiplication and \(j\) acting by \(t_5\sigma\).

Hilbert's Theorem 90 gives \(a\in K^\times\) with
\(\sigma(a)=u_5a\). The \(E\)-line of these eigenvectors is stable
under conjugation, so a second application permits \(\bar a=a\).
Since \(\sigma(\lambda_5)/\lambda_5\equiv2\bmod\lambda_5\), the
relation for \(a\) shows that \(v_K(a)\equiv1\bmod4\). Multiplying
\(a\) by a power of \(5\) gives \(v_K(a)=1\). The trace Hermitian
form
\[
 h_a(x,y)=\operatorname{Tr}_{K/E}(ax\bar y)
\]
makes \(t_5\sigma\) unitary. Thus \(\tau_7\) is adjoint to
\(h_{a/\varphi}\). The different of \(K/E\) has exponent three
and \(\varphi\) is a unit, so the dual of
\(\lambda_5^m\OO_K\) is \(\lambda_5^{-4-m}\OO_K\).
Consequently \(I_5=\lambda_5^{-2}\OO_K\) is self-dual.
Take its stabilizer \(K_{7,5}\), whose special-unitary part is
hyperspecial. Multiplication by \(\zeta\) and the operator \(j\)
both preserve \(I_5\).

\subsubsection{The remaining primes.}
At an odd nonsplit prime other than \(5,7\), the cyclic order is
maximal and stable under \(\tau_7\). The associated Hermitian lattice
can be scaled to be self-dual. At split odd primes use the maximal
matrix orders from the same cyclic presentation. These stabilizers
contain \(\zeta\), and \(j\) preserves the defining lattices.
At \(2\) take
\[
 \mathbf U_7(\Q_2)\simeq B_w^\times,\qquad
 K_{7,2}=\OO_{B_w}^\times,\qquad
 P_{7,2}=\operatorname{SL}_1(B_w).
\]
The resulting family is hyperspecial away from \(2,7\).

\subsection{The involution with nonsplit form at three}
\label{subsec:second-involution}

For the second construction we move the nonsplit local form from
\(7\) to \(3\), keeping the same division algebra. We first recall
the reciprocity condition that permits this choice. Call a nonsplit
finite prime a \emph{defect} if the prescribed group there is
non-quasi-split.

\begin{lemma}[Parity of the local forms]\label{lem:unitary-parity}
Let \(\ell/\Q\) be an imaginary quadratic extension. Prescribe
local unitary inner forms of degree four over \(\ell/\Q\),
quasi-split at almost all primes, with real signature \((4-q,q)\).
At a split prime \(p\), let \(\eta_p=4\operatorname{inv}_w(B_w)\bmod2\),
where \(B_w\) is the degree-four algebra of the local form at
one of the places \(w\mid p\). The prescribed forms are realized
globally if and only if
\[
  \sum_{p\ \mathrm{split}}\eta_p
  +\#\{\text{defects}\}+q=0\pmod 2.
\]
\end{lemma}

\begin{proof}
The local-global classification of unitary inner forms identifies
the obstruction with the sum of the local classes in
\(\Z/2\Z\)~\cite[Lemma~1.2.1 and Proposition~1.2.3]{HL}.
At a split prime, the Brauer invariant belongs to
\(\tfrac14\Z/\Z\). Pairing with the order-two element of the
dual centre fixed by the outer action sends \(k/4\) to \(k\bmod2\).
The opposite algebra has the same parity, so either choice
of \(w\) gives the same contribution. At a nonsplit finite
prime, the quasi-split and non-quasi-split groups contribute
zero and one, respectively. At infinity the determinant-sign
class relative to the quasi-split signature \((2,2)\) is
\(q-2\bmod2\). This gives the stated criterion.
\end{proof}

For \(B\) and signature \((2,2)\), only \(2\) contributes to the
split sum and its contribution is one. The number of defects is
therefore odd. The explicit involution \(\tau_7\) realizes this
with the single defect \(7\). Prescribe instead the non-quasi-split
form at \(3\), keeping the split local data and the real signature.
Lemma~\ref{lem:unitary-parity} gives a global form. Its Brauer
invariants over \(\ell\) are those of \(B\), so it is
\(\mathbf G_3=\SU(B,\tau_3)\) for a unitary involution
\(\tau_3\) on \(B\). Write
\(\mathbf U_3=\operatorname{U}(B,\tau_3)\).

We take the following full unitary stabilizers \(K_{3,p}\), with
\(P_{3,p}=K_{3,p}\cap\mathbf G_3(\Q_p)\).

At \(2\) use the same division-algebra parahoric as for
\(\mathbf G_7\). At \(3\) the extension \(E=\ell_3\) is
unramified quadratic, and a Hermitian model for the lattice is
\begin{equation}\label{eq:three-hermitian-lattice}
 h_3=\operatorname{diag}(1,1,1,3),\qquad M_3=\OO_E^4,\qquad
 P_{3,3}=\SU(h_3)(\Q_3)\cap\operatorname{GL}(M_3).
\end{equation}
The Hermitian space has Witt index one. The reduced form on
\(M_3/3M_3\) has a one-dimensional radical, and the reductive
quotient of \(P_{3,3}\) is \(\operatorname{U}_3(\F_3)\).
At \(7\) put \(E=\Q_7(\delta)\) and choose a hyperbolic basis
\(e_1,e_2,f_1,f_2\), with \(h(e_i,f_j)=\delta_{ij}\). The
lattice
\[
 M_{3,7}=\bigoplus_{i=1}^2(\OO_E e_i\oplus\delta\OO_E f_i)
\]
has \(M_{3,7}^{\#}=\delta^{-1}M_{3,7}\). The form
\(\delta^{-1}h\) reduces to a nondegenerate alternating form,
so this lattice gives the special maximal parahoric with
reductive quotient \(\operatorname{Sp}_4(\F_7)\). The unitary
stabilizer contains the map \(e_1\mapsto\beta e_1\),
\(f_1\mapsto\bar\beta^{-1}f_1\) fixing the other hyperbolic
pair. It has reduced norm \(\alpha\), and every element of
the stabilizer has determinant residue one by its symplectic
reduction. At the remaining nonsplit primes choose self-dual
lattices, and at the remaining split primes choose maximal
matrix orders. The resulting hyperspecial levels agree with
those of a fixed integral model at almost all primes.

The two rational groups are anisotropic. A proper parabolic of
\(\operatorname{SU}(B,\tau_r)\) over \(\Q\) would give a nonzero
proper isotropic right ideal in \(B\), and a division algebra
has no such ideal. Thus their arithmetic lattices are cocompact.

\subsection{The real orthogonal realization}
\label{subsec:orthogonal-obstruction}

Over \(\R\) the exterior square realizes the exceptional
isomorphism \(A_3=D_3\), identifying \(D\) with the type-IV domain
of signature \((2,4)\). Over \(\ell\), the inner form of type \(A_3\)
is defined by the class \([B]\). Applying the exterior square to
its projective cocycle gives a degree-six algebra of class \(2[B]\),
since a scalar acts on the exterior square by its square.
The class has invariant \(1/2\) at \(w\) by
Lemma~\ref{lem:division-algebra}. A six-dimensional quadratic
space over \(\Q\) would give a split degree-six algebra for the
orthogonal representation, also after extension to \(\ell\).
The nontrivial Brauer class excludes this realization over \(\Q\).

\section{Construction of the fourfolds}\label{sec:three-quotients}

We impose local conditions on the two arithmetic families to remove
their torsion. In the first family the reduced norm gives a double
cover. On this cover the product of the deck involution with a
commuting involution is again free. The two quotients of the cover
both have Euler characteristic six.

Define the principal arithmetic lattices \(\Lambda_r\) and the
integral unitary group \(\mathcal U_7\) by
\[
 \Lambda_r=\mathbf G_r(\Q)\cap\prod_p P_{r,p}\quad(r=7,3),
 \qquad
 \mathcal U_7=\mathbf U_7(\Q)\cap\prod_pK_{7,p}.
\]
Write \(\bar\Lambda_r\) for the projective image of \(\Lambda_r\).
The scalar subgroup in each integral group is \(\{\pm1\}\).
Write \(r_w\) for reduction of
a unit at \(w\) to \(\F_{16}^\times\), and \(C_d\) for the cyclic
subgroup of order \(d\) when \(d\mid15\). The local norm-one
parahoric \(\operatorname{SL}_1(B_w)\) surjects onto
\(\F_{16}^\times\) under \(r_w\). In fact each residue unit lifts
to a Teichm\"uller unit in the unramified quartic subfield. Its
reduced norm is its field norm, the fifteenth power of the lift,
which equals one. Strong approximation for \(\mathbf G_r\) away
from the noncompact real place gives the same surjectivity on
\(\Lambda_r\), independently of conditions at other finite primes.

For the volume calculation use the normalization of
\cite[\S2.4]{PYA3}. With \(\chi_{-7}\) the quadratic character of
\(\ell\), Prasad's formula is
\[
 \mu(\Lambda_r)=R\prod_p e'(P_{r,p}),\qquad
 R=2^{-3}\zeta_\Q(-1)L(-2,\chi_{-7})\zeta_\Q(-3)=\frac1{5040}.
\]
The evaluation uses \(L(-2,\chi_{-7})=-16/7\), obtained from the
third Bernoulli polynomial with the positive residues \(1,2,4\)
and the negative residues \(3,5,6\) modulo \(7\). Since
\(\chi_{\mathrm{top}}(Q^4)=6\) and the rational centre has order two,
\[
 e_{\mathrm{orb}}(\bar\Lambda_r)=6\cdot2\,\mu(\Lambda_r).
\]
The centre factor accounts for the scalar kernel of the action on
\(D\).

\subsection{The residue kernel defining \texorpdfstring{\(X_7\)}{X7}}

The extension from the special unitary group to the unitary group
supplies the sign character that will define the common cover.

\begin{lemma}\label{lem:determinant-extension}
Reduced norm maps \(\mathcal U_7\) onto \(\{\pm1\}\) with kernel
\(\Lambda_7\). In particular,
\([\overline{\mathcal U}_7:\bar\Lambda_7]=2\).
\end{lemma}

\begin{proof}
An integral unitary element has reduced norm in
\(\OO_\ell^\times=\{\pm1\}\). Over \(\Q\), the fibre of reduced
norm above \(-1\) is a torsor under \(\mathbf G_7\). It has a
point at every finite prime by local \(H^1\)-vanishing and at
infinity by the determinant map on \(\operatorname U(2,2)\).
The Hasse principle for simply connected groups gives a rational
point. The fibre also meets each \(K_{7,p}\). In the matrix
cases use an integral orthogonal line, or a determinant \(-1\)
integral matrix at a split prime. At \(2\) use surjectivity of
the reduced norm on division-algebra units. Strong approximation
for \(\mathbf G_7\) moves the rational point into all the compact
stabilizers \cite[Chapters~6--7]{PRbook}. The scalar \(-1\) has
reduced norm one, so projectivization preserves the index.
\end{proof}

The scalar \(-1\) reduces to one at \(w\). We can therefore define
\begin{equation}\label{eq:first-kernel}
 \rho_5:\overline{\mathcal U}_7\longrightarrow
           \F_{16}^\times/C_3\simeq C_5,\qquad
 \Pi_7=\ker\rho_5 .
\end{equation}
The class of \(\zeta\) maps to a generator of the residue quotient.

Here the only nontrivial local volume factors are
\(e'(P_{7,2})=(2-1)(2^2-1)(2^3-1)=21\) and \(e'(P_{7,7})=48\).
At \(7\) the factor is the order ratio of
\(\operatorname{Sp}_4(\F_7)\) and \(\operatorname{SO}_4^-(\F_7)\)
multiplied by \(7^{-2}\), the dimension correction in the
volume formula. This gives \(7^2-1\).
Consequently \(\mu(\Lambda_7)=1/5\), and
\begin{equation}\label{eq:first-volumes}
 e_{\mathrm{orb}}(\bar\Lambda_7)=\frac{12}{5},\qquad
 e_{\mathrm{orb}}(\overline{\mathcal U}_7)=\frac65,\qquad
 e_{\mathrm{orb}}(\Pi_7)=6 .
\end{equation}

\begin{lemma}\label{lem:finite-quadratic-obstruction}
The nonsplit quadratic four-space over \(\F_7\) has no orthogonal
automorphism \(J\) satisfying \(J^2=-I\).
\end{lemma}

\begin{proof}
If \(J\) existed, it would give the space dimension two over
\(\F_{49}=\F_7[i]\), with \(i\) acting as \(J\).
For the symmetric form \(b\), the expression
\[
 H(x,y)=b(x,y)+i\,b(x,Jy)
\]
is then a nondegenerate Hermitian form over \(\F_{49}/\F_7\).
An isotropic line for \(H\) would give a totally isotropic
\(\F_7\)-plane for \(b\). Every two-dimensional Hermitian space
over the finite field has an isotropic line, contradicting the
Witt index of the nonsplit quadratic space.
\end{proof}

\begin{proposition}\label{prop:first-lattice}
The group \(\Pi_7\) is torsion-free. Its quotient
\(X_7=\Pi_7\backslash D\) is a smooth projective fourfold of
Euler characteristic six.
\end{proposition}

\begin{proof}
It is enough to exclude prime-order elements of \(\Pi_7\).
A projective involution would lift to \(u\in\mathcal U_7\) with
\(u^2=\pm1\). In a division algebra \(u^2=1\) forces \(u\) to be
scalar. If \(u^2=-1\), its reduction on \(q^-\) contradicts
Lemma~\ref{lem:finite-quadratic-obstruction}.

For odd prime order \(p\), a choice of sign gives a lift \(u\)
of order \(p\). The field \(\ell(\zeta_p)\) embeds in \(B\), so
its degree over \(\ell\) divides four. This degree is \(p-1\)
for \(p\ne7\), and three for \(p=7\). Thus \(p=3\) or \(5\).
For \(p=3\) the reduced characteristic polynomial of \(u\) is
\((T^2+T+1)^2\). The two eigenvalues lie in \(\Q_7\) and each
two-dimensional eigenspace is totally isotropic for the
Hermitian form. On an eigenspace of eigenvalue \(\lambda\),
unitarity multiplies the pairing by \(\lambda^2\ne1\).
This contradicts Witt index one at \(7\).
For \(p=5\) the pro-\(2\) kernel of reduction at \(w\) cannot
contain \(u\), so its residue of order five survives under
\(\rho_5\).

The quotient is compact by anisotropy, smooth by torsion-freeness
and projective by the invariant metric. Its Euler characteristic
is given by \eqref{eq:first-volumes}.
\end{proof}

\subsection{The residue kernels defining \texorpdfstring{\(X_3\)}{X3}}

At \(3\) the reduced Hermitian form has a radical line. Imposing
the identity action on this line excludes both the central sign
and elements of order five. The character at \(2\) will exclude
order three.

Use the lattice of \eqref{eq:three-hermitian-lattice}. An element
of \(P_{3,3}\) preserves the lattice and its dual, and has matrix
\[
 g=\begin{pmatrix}A&3b\\c&d\end{pmatrix}.
\]
With bars denoting reduction in this calculation, the unitary
and determinant-one equations give
\(\bar A\in\operatorname U_3(\F_3)\) and
\(\bar d=(\det\bar A)^{-1}\). Define
\(\kappa_3(g)=\det\bar A\in\operatorname U_1(\F_3)\simeq C_4\).
Diagonal norm-one units give every residue determinant, so
\(\kappa_3\) is onto. In particular \(\kappa_3(-I)=-1\).

Let \(\kappa_2\) be \(r_w\) followed by
\(\F_{16}^\times\to\F_{16}^\times/C_5\).
Strong approximation makes \((r_w,\kappa_3)\) on \(\Lambda_3\)
surjective onto \(\F_{16}^\times\times C_4\). Put
\begin{equation}\label{eq:second-kernel}
 \Delta_3=\ker(\kappa_2,\kappa_3)\subset\Lambda_3,\qquad
 \Pi_3=\text{the projective image of }\Delta_3 .
\end{equation}
Then \([\Lambda_3:\Delta_3]=12\) and
\(\Delta_3\to\Pi_3\) is an isomorphism, since \(-I\notin\Delta_3\).
The image of \(\Delta_3\) under the joint surjection is
\(C_5\times\{1\}\). In particular \(r_w\) induces a surjection
\begin{equation}\label{eq:three-dyadic-cover}
 r_w:\Pi_3\twoheadrightarrow C_5 .
\end{equation}

The local factors are \(e'(P_{3,2})=21\) and
\(e'(P_{3,3})=(3-1)(3^2+1)=20\). The latter comes from comparing
the two reductive quotients \(\operatorname{SU}_4(\F_3)\) and
\(\operatorname U_3(\F_3)\) with the dimension correction
\(3^{-3}\). Therefore \(\mu(\Lambda_3)=1/12\), and
\begin{equation}\label{eq:second-volumes}
 e_{\mathrm{orb}}(\bar\Lambda_3)=1,\qquad
 [\bar\Lambda_3:\Pi_3]=6,\qquad
 \bar\Lambda_3/\Pi_3\simeq C_6.
\end{equation}
The order-twelve quotient of \(\Lambda_3\) is
\(C_3\times C_4\), and the projective quotient divides out the
order-two image of \(-I\).

\begin{proposition}\label{prop:second-lattice}
The group \(\Pi_3\) is torsion-free. Its quotient
\(X_3=\Pi_3\backslash D\) is a smooth projective fourfold of
Euler characteristic six.
\end{proposition}

\begin{proof}
Work in \(\Delta_3\). The cyclotomic degree condition used for
\(\Pi_7\) leaves only prime orders \(2,3,5\). An involution in
\(B^\times\) is \(-1\), which fails the condition at \(3\).
An element of order three has residue of order three under
\(r_w\), since the reduction kernel is pro-\(2\). It fails the
condition \(\kappa_2=1\).

An element of order five would have reduced characteristic
polynomial \(\Phi_5(T)\). In the reduction at \(3\) the condition
\(\kappa_3=1\) forces it to act trivially on the radical line.
Thus \(1\) would be a root of \(\Phi_5(T)\bmod 3\), whereas
\(\Phi_5(1)=5\) is a unit there. This excludes the last prime
order. The other assertions follow from
\eqref{eq:second-volumes} and the construction of compact quotients
in \S\ref{subsec:quotient-isomorphisms}.
\end{proof}

\subsection{The common cover and the third quotient}

Put \(v=j^2\). By \eqref{eq:phi-identities},
\(\tau_7(v)=v^{-1}\), \(v^2=\alpha\) and
\(\operatorname{Nrd}(v)=\alpha^2\).
Its projective class \(s\) is an involution. It normalizes
\(\overline{\mathcal U}_7\): conjugation by \(v\) preserves
the odd local lattices and acts on the dyadic residue field by
\(x\mapsto x^4\). The reduced-norm valuation of \(v\) at \(w\)
is two, and scalar multiplication changes it by a multiple of
four, so \(s\notin\overline{\mathcal U}_7\). We have
\[
 \Gamma_7=\overline{\mathcal U}_7\rtimes\langle s\rangle.
\]

Let \(\eta([u])=\operatorname{Nrd}(u)\in\{\pm1\}\) for
\([u]\in\overline{\mathcal U}_7\). The joint character
\((\rho_5,\eta)\) is onto because the residue of \(\zeta\) has
order five and \(\zeta\) has reduced norm one. Conjugation by
\(s\) inverts the order-five quotient and preserves \(\eta\).
Extend \(\eta\) by \(\eta(s)=1\). The two characters and
the image of \(s\) define a surjection
\[
 \Omega:\Gamma_7\twoheadrightarrow D_{10}\times\{\pm1\},
 \qquad D_{10}=C_5\rtimes\langle s\rangle,
\]
where \(\langle s\rangle\) acts by inversion. Put
\(\Pi_Y=\ker\Omega\) and \(\iota=(1,-1)\). The inverse images
of \(\langle\iota\rangle\) and \(\langle s\iota\rangle\) are
\(\Pi_7\) and
\[
 \Pi'_7=\Omega^{-1}(\langle s\iota\rangle),
\]
respectively. Thus \(\Pi_Y\) has index two in each.

\begin{lemma}\label{lem:involution-norm}
If a nonscalar \(g\in B^\times\) satisfies \(g^2=c\in\ell^\times\),
then \(\operatorname{Nrd}(g)=c^2\).
\end{lemma}

\begin{proof}
The minimal polynomial is \(T^2-c\), since a split polynomial
would force \(g\) to be scalar in a division algebra. The reduced
characteristic polynomial is its square.
\end{proof}

\begin{proposition}\label{prop:common-cover}
The group \(\Pi'_7\) is torsion-free. The smooth projective
fourfold \(X'_7=\Pi'_7\backslash D\) has Euler characteristic
six. The connected quotient \(Y=\Pi_Y\backslash D\) has Euler
characteristic twelve, and the involutions \(\iota\) and
\(s\iota\) on \(Y\) give connected \'etale double covers of
\(X_7\) and \(X'_7\), respectively.
\end{proposition}

\begin{proof}
The subgroup \(\Pi_Y\) is torsion-free because it lies in \(\Pi_7\).
Any torsion element in \(\Pi'_7\) would therefore be a projective
involution over \(s\iota\). Choose its representative \(g=u_0v\)
with \(\operatorname{Nrd}(u_0)=-1\). Then \(g^2\) is scalar, so
\(\operatorname{Nrd}(g)\) is a square in \(\ell\) by
Lemma~\ref{lem:involution-norm}. On the other hand
\(\operatorname{Nrd}(g)=-\alpha^2\), which would make \(-1\)
a square in \(\ell\). This is impossible.
The subgroup inclusions give the connected
\'etale covers. The Euler characteristics follow by multiplicativity
from that of \(X_7\).
\end{proof}

\subsection{Congruence covers and distinction of the examples}

The conditions \(\kappa_2=\kappa_3=1\) are compact open on the
finite adelic group of \(\mathbf G_3\). Thus \(\Delta_3\) is a
congruence subgroup and its projective image uniformizes \(X_3\).
For the first family, \(\Pi_Y\) is the projective image of the
elements of \(\Lambda_7\) with residue in \(C_3\), again a compact
open condition on the simply connected group. In particular,
\(Y\) gives a finite congruence cover of each of \(X_7,X'_7\).

\begin{lemma}\label{lem:rational-commensurator}
Let \(r,r'\in\{7,3\}\). If a holomorphic automorphism of \(D\)
conjugates a subgroup commensurable with \(\bar\Lambda_r\) to one
commensurable with \(\bar\Lambda_{r'}\), it induces a rational
isomorphism of the corresponding adjoint groups. In particular the
holomorphic commensurator of \(\bar\Lambda_r\) lies in
\(\Aut(D)^0\) and is represented by rational similitudes of
\((B,\tau_r)\) of positive multiplier.
\end{lemma}

\begin{proof}
Conjugation induces a real algebraic isomorphism of the adjoint
groups. It takes a finite-index subgroup of the principal lattice
into the rational points of the second group. The subgroup is
Zariski-dense by Borel density, so the graph argument of
\S\ref{subsec:quotient-isomorphisms} gives rationality.

For \(r=r'\), an element of the second holomorphic component
induces the diagram involution of type \(A_3\). After passing to
\(\ell\), this involution would exchange the Tits algebras \(B\)
and \(B^{\rm op}\)~\cite[Proposition~2.1]{QMT}. But \(2[B]\)
has invariant \(1/2\) at \(w\), so these algebras are not
isomorphic. This excludes the second component. Hilbert's
Theorem~90 lifts the resulting rational adjoint point to a
rational similitude. Its real multiplier is positive because
the point acts through \(\Aut(D)^0\).
\end{proof}

\begin{proposition}\label{prop:three-distinct}
The fourfolds \(X_7\) and \(X'_7\) are nonbiholomorphic and
commensurable. The fourfold \(X_3\) is commensurable with neither
of them.
\end{proposition}

\begin{proof}
At \(w\mid2\), reduced norm defines the character
\[
 \nu_2:\operatorname{PGL}_1(B_w)\longrightarrow\Z/4\Z,
 \qquad [g]\longmapsto v_w(\operatorname{Nrd}(g))\pmod4 .
\]
An algebraic automorphism of the local adjoint group preserves
its kernel. Inner automorphisms preserve reduced norm, while
a diagram automorphism changes the norm valuation by a sign.
Here \(\nu_2(\Pi_7)=\{0\}\) and
\(\nu_2(\Pi'_7)=\{0,2\}\), since \(s=[j^2]\) has valuation two.
A biholomorphism would lift to a conjugacy in \(\Aut(D)\) by
Lemma~\ref{lem:quotientnormalizer}. Lemma~\ref{lem:rational-commensurator}
then gives a rational isomorphism of the adjoint groups. Its
localization at \(2\) contradicts the two images of \(\nu_2\).

The common double cover gives commensurability of the first
two examples. A common cover with \(X_3\) would give a conjugacy
between finite-index subgroups, and the same rational descent
would identify the two adjoint forms over \(\Q\). At \(3\),
the form for \(X_7\) has rank two and that for \(X_3\) has
rank one. This excludes that isomorphism. Strong rigidity
gives the same obstruction to abstract commensurability
of the lattices \cite{Margulis}.
\end{proof}

\subsection{The common cyclic cover and first homology}

\begin{proposition}\label{prop:homology-quotients}
Let \(K\) be the kernel of the dyadic residue character
\(r_w:\Pi_Y\to C_3\). The fourfold \(Z=K\backslash D\) is a
connected cyclic \'etale cover of both \(X_7\) and \(X'_7\) of
degree six. Both maps factor through the degree-three cyclic
\'etale cover \(Z\to Y\).
Consequently \(H_1(X_7,\Z)\) and \(H_1(X'_7,\Z)\) each surject
onto \(C_6\), and \(H_1(Y,\Z)\) surjects onto \(C_3\).
In the second family, \(H_1(X_3,\Z)\) surjects onto \(C_5\).
\end{proposition}

\begin{proof}
The residue map on \(\Lambda_7\) is onto \(\F_{16}^\times\).
Since \(\Pi_Y\) is the projective image of the elements of
\(\Lambda_7\) with residue in \(C_3\), its residue map is onto
\(C_3\). It descends under projectivization since \(r_w(-1)=1\).
A unit at \(w\) acts trivially by conjugation on
the residue field, while \(v=j^2\) acts by fourth powering.
Both actions are trivial on \(C_3\). Therefore \(K\) is
normal in \(\Pi_7\) and \(\Pi'_7\), and each of the quotients
by \(K\) is a central extension of \(C_2\) by \(C_3\). A lift
of the generator of \(C_2\) and the central subgroup generate
a commutative group of order six, hence \(C_6\). The inclusions
of lattices give the stated covers, and the deck group
quotients factor through first integral homology. The character
for \(X_3\) is \eqref{eq:three-dyadic-cover}.
\end{proof}

\section{Cohomology and the canonical root}
\label{sec:cohomology}

The fourfolds constructed in \S\ref{sec:three-quotients} have Euler
characteristic six. The compact dual already supplies six independent even
classes. To decide whether they account for the whole cohomology, we use the
signature \((2,2)\) of the unitary group. Its Shimura representation is an
exterior square, and purity constrains the six pairwise sums of four Satake
exponents. We then descend the tautological bundle of positive planes to
construct a fourth root of the canonical bundle and to identify the integral
middle classes.

\subsection{The PEL datum}
\label{subsec:regular-pel}

Fix one of the involutions \(\tau=\tau_r\) of
\S\ref{sec:arithmetic-datum}, and write \(G^{\mathrm{sim}}_r=\operatorname{GU}(B,\tau)\).
It acts by left multiplication on \(B\), viewed as a right \(B\)-module. Set
\(\delta=\sqrt{-7}\) and consider the rational pairing
\[
 \psi(x,y)=\Tr_{\ell/\Q}\Trd_{B/\ell}\bigl(-\delta\,\tau(x)yb\bigr),
\]
where \(b\) is a \(\tau\)-symmetric element. At the real place write
\(\tau(x)=H^{-1}x^*H\) with \(H=\operatorname{diag}(1,1,-1,-1)\).
Choose \(b\) so that \(bH\) is positive definite. This is an open condition
on the real symmetric subspace, so rational symmetric elements satisfying
it exist. Cyclicity of the reduced trace and
\(\overline{\delta}=-\delta\) make \(\psi\) alternating. Its nondegeneracy
follows from that of the trace pairing. The adjoint on the right
endomorphism algebra is \(a\mapsto b\tau(a)b^{-1}\), with positive
Gram matrix \(Hb^{-1}=(bH)^{-1}\). Left multiplication by
\(g\in G_r^{\mathrm{sim}}\) scales \(\psi\) by the multiplier of \(g\).

At the positive plane spanned by the first two coordinate vectors, the
complex structure on \(B_{\R}\) is left multiplication by \(iH\). The
other planes give its conjugates. With the corresponding polarization sign,
\(\psi(x,iHx)\) is positive for \(x\ne0\). A stable lattice and an integral
multiple of \(\psi\) give a PEL datum and, at sufficiently small level, a
polarized abelian scheme of relative dimension \(16\). The two embeddings
of \(\ell\) have Hodge multiplicity eight each. Thus the reflex field is
\(\Q\), and the varieties are the simple unitary Shimura varieties of
\cite[\S1]{Kottwitz92}. The Hodge cocharacter has two weights one and two
weights zero on the split four-dimensional factor. The corresponding
representation of the \(\GL_4\) factor of the dual group is
\(\bigwedge^2\mathrm{Std}\), up to duality. We use the same PEL datum
in \S\ref{sec:rational-models}.

\subsection{Odd cohomology}
\label{subsec:odd-cohomology}

\begin{lemma}\label{lem:odd-cohomology}
Let \(Z\) be a smooth compact quotient of \(D\) by the projective image
of a congruence subgroup of either of the unitary groups
\(\operatorname U(B,\tau_7)\) and \(\operatorname U(B,\tau_3)\).
Then \(H^i(Z,\Q)=0\) for odd \(i\). The same holds for a smooth
quotient admitting a finite \'etale cover of this form.
\end{lemma}

\begin{proof}
We first work at smooth PEL level. Let \(\pi_f\) be a finite
automorphic representation with a nonzero multiplicity space \(W_i\) in
degree \(i\) of constant-coefficient cohomology. At a good prime \(p\)
write \(P_i(T)=\det(1-T\operatorname{Fr}_p\mid W_i)\), and let
\(P_{\pi,p}\) be the normalized Shimura polynomial. Kottwitz's trace
identity gives
\[
 \prod_i P_i(T)^{(-1)^i}=P_{\pi,p}(T)^{a(\pi_f)}
\]
for an integer \(a(\pi_f)\) \cite[(5.6) and (6.1)]{Kottwitz92}.
By purity, inverse roots of \(P_i\) have weight \(i\). In particular,
no inverse root can cancel between different degrees. Hence
\(a(\pi_f)\ne0\), and each inverse root of \(P_{\pi,p}\) occurs in
exactly the degree given by its weight, with multiplicity multiplied
by \(\lvert a(\pi_f)\rvert\). All the weights have the same parity.

Restrict the corresponding automorphic representation to the
multiplier-one group and take a cohomological constituent. The
unitary normalization and the relation with the similitude
cohomology are as in \cite[\S A.4]{ClozelLabesse99}. At a split
prime the similitude group is the direct product of the unitary
factor and the multiplier torus, so restriction retains the
unitary parameter. By \cite[Theorem~A.5.2(b)]{ClozelLabesse99}
the constituent has weak base change to \(B^\times(\mathbf A_\ell)\). The division-place hypothesis
holds because \(2\) splits in \(\ell\) and \(\operatorname U(B,\tau)(\Q_2)
\simeq B_w^\times\) with \(B_w\) division. Anisotropy modulo the centre
puts the transfer in the discrete spectrum, and the global
Jacquet--Langlands correspondence sends it to a discrete representation
of \(\GL_4(\mathbf A_\ell)\) with the same local components at the split
places of \(B\) \cite[Theorem~5.1(a)]{Badulescu08}. We use the unitary
normalization. The additional central factor of the similitude parameter
has modulus one, as in the Artin central-character extension in
\cite[proof of Proposition~A.4.3]{ClozelLabesse99}.

Choose a good rational prime \(p\) split in \(\ell\), outside the
exceptional set for the transfer. Write \(a_i=\log_p|z_i|\) for the
exponents of the four Satake eigenvalues. The \(\bigwedge^2\) factor and
the weight normalization in dimension four give the six weights
\begin{equation}\label{eq:six-weights}
 4+2(a_i+a_j)\qquad(1\le i<j\le4).
\end{equation}
Dualizing changes the sign of the second term and has the same effect
on parity. The discrete-spectrum classification writes the transferred
representation as \(\operatorname{MW}(\sigma,s)\), with \(\sigma\)
unitary cuspidal on \(\GL_m\) and \(ms=4\).
Its exponents are
\[
 b_j+\frac{s-1}{2}-u\qquad (1\le j\le m,\quad 0\le u<s),
 \qquad -\tfrac12<b_j<\tfrac12,\quad \sum_j b_j=0.
\]
The bound is the generic unitary bound for \(\sigma\), and the sum
is zero by unitarity of its central character
\cite[\S\S4.4--4.5]{Badulescu08}. Since all six weights have the
same parity, subtracting the weights for pairs \((i,j)\) and
\((i,k)\) gives \(2(a_j-a_k)\in2\Z\). Taking \(u=0\) in
the preceding list gives \(b_j-b_{j'}\in\Z\). Since the \(b_j\) lie
in an open interval of length one and sum to zero, all are zero.
Thus the exponents are exactly
\begin{equation}\label{eq:pure-exponents}
 a_{j,u}=\frac{s-1}{2}-u
 \qquad (1\le j\le m,\quad 0\le u<s).
\end{equation}
Each pair sum is integral, so every weight in \eqref{eq:six-weights}
is even.

To compare with the original congruence level, extend the compact
open unitary conditions to compact open similitude conditions with
unit multipliers, and choose a sufficiently small level. Locally one
can adjoin a sufficiently small group of central scalar units.
A positive rational multiplier that is a unit at every finite prime
is one. Hence the distinguished component at small similitude level
gives a finite \'etale cover of the given quotient. Pullback is
injective over \(\Q\) by the trace map, which proves both assertions.
\end{proof}

\subsection{Betti and Hodge numbers}

\begin{proposition}\label{prop:betti}
For \(X=X_7,X'_7,X_3\), one has
\[
 (b_0,\ldots,b_8)(X)=(1,0,1,0,2,0,1,0,1).
\]
The Hodge numbers are zero off the diagonal, and
\[
 (h^{0,0},h^{1,1},h^{2,2},h^{3,3},h^{4,4})(X)=(1,1,2,1,1).
\]
In particular, all three varieties are fake quadric fourfolds.
\end{proposition}

\begin{proof}
The defining unitary conditions for \(X_7\) and \(X_3\) are
congruence conditions, as is the determinant-one condition defining \(Y\).
Thus Lemma~\ref{lem:odd-cohomology} applies to each of these three
quotients, and pullback from \(X'_7\) to \(Y\) gives the remaining
vanishing.

The compact-dual map embeds \(H^*(Q^4,\C)\) into \(H^*(X,\C)\).
Indeed, its invariant representatives are parallel, so on the compact
quotient a nonzero one is harmonic and cannot be exact
\cite[Proposition~3.9]{KobayashiOno90}. Thus the even Betti numbers are
at least \(1,1,2,1,1\) in order. Their sum is \(\chi_{\rm top}(X)=6\),
so all the inequalities are equalities. The invariant forms have type
\((p,p)\) in degree \(2p\), proving the Hodge assertion.
\end{proof}

\subsection{Homogeneous bundles and the canonical root}
\label{subsec:canonical-root}

The tangent space at a positive plane \(S\) is the space of maps
from \(S\) to its quotient in the standard four-space. The corresponding
formula for the canonical line becomes a fourth power once we lift
the projective action. At \(7\), the nonsplit quadratic form used in
the construction supplies the character needed for the lift.

\begin{lemma}\label{lem:linear-lift}
The projective representations of \(\Pi_7,\Pi'_7,\Pi_3\) lift
to \(\mathrm U(2,2)\) with determinants of order dividing two.
The lift of \(\Pi_3\) takes values in \(\SU(2,2)\).
\end{lemma}

\begin{proof}
The scalar subgroup of \(\mathcal U_7\) is \(\{\pm I\}\).
Reduction at \(7\) gives the orthogonal group of the nonsplit
quadratic four-space in \S\ref{subsec:integral-seven}. Composing
with the spinor norm gives a character \(\theta\) with values in
\(\{\pm1\}\). It takes \(-I\) to the determinant square class of
the quadratic form, which is nonsquare. Thus
\[
 \overline{\mathcal U}_7\longrightarrow\mathrm U(2,2),
 \qquad [u]\longmapsto\theta(u)u
\]
is a well-defined lift. Its determinant is the reduced norm of \(u\).

Put \(v=j^2\), and choose \(z\in\C\) with \(z^2=\alpha\) and
\(|z|=1\). The identities \(v^2=\alpha\), \(\Nrd(v)=\alpha^2\)
and \(\tau_7(v)=v^{-1}\) give a unitary lift \(z^{-1}v\) of
\(s=[v]\) with square and determinant one. Since \(v\) preserves
the lattice at \(7\), its orthogonal reduction preserves the spinor
norm under conjugation. The lift therefore extends to the semidirect
product \(\Gamma_7=\overline{\mathcal U}_7\rtimes\langle s\rangle\)
of \S\ref{sec:three-quotients}, and restricts to \(\Pi_7\) and
\(\Pi'_7\). Finally, by construction \(\Delta_3\subset\SU(B,\tau_3)(\Q)\)
maps isomorphically to \(\Pi_3\), giving the last lift.
\end{proof}

The tautological sequence on \(D\) descends under these lifts,
giving algebraic bundles
\begin{equation}\label{eq:tautological-sequence}
 0\longrightarrow S\longrightarrow V\longrightarrow Q
 \longrightarrow0,\qquad \rk S=\rk Q=2.
\end{equation}
Here \(V\) is the flat standard bundle. We put \(A=\det S\) and
\(h=c_1(A)\). In integral cohomology we use the subscript
\(\mathrm{free}\) for the quotient by torsion.

\begin{proposition}\label{prop:canonical-root}
On each of \(X_7,X'_7,X_3\), the line bundle \(A\) is ample and
\[
 K_X\simeq A^{\otimes4},\qquad \int_X h^4=2.
\]
The class \(h\) generates \(H^2(X,\Z)_{\mathrm{free}}\). The Chern
numbers of \(T_X\) are
\[
 (c_1^4,c_1^2c_2,c_2^2,c_1c_3,c_4)[X]=(512,224,98,48,6),
\]
and for \(t\in\Z\) one has
\[
 \chi(X,A^{\otimes t})=\frac{(t-1)(t-2)^2(t-3)}{12}.
\]
\end{proposition}

\begin{proof}
The identity \(T_X=\Hom(S,Q)\) gives
\[
 K_X\simeq(\det S)^{\otimes4}\otimes(\det V)^{\otimes(-2)}.
\]
The character of \(\det V\) has square one by
Lemma~\ref{lem:linear-lift}, giving the fourth root and its ampleness.
Hirzebruch proportionality for homogeneous bundles has factor
\(\chi_{\mathrm{top}}(X)/\chi_{\mathrm{top}}(Q^4)=1\)
\cite[\S4]{KobayashiOno90}. The compact-dual class corresponding to
\(h\) is the inverse Pl\"ucker class. Its fourth power has degree two,
so the same holds for \(h\). Since \(H^2(X,\Z)_{\mathrm{free}}\)
has rank one, if \(h\) were \(d\) times a generator then \(d^4\)
would divide two. Thus \(h\) is primitive.

For the Chern numbers, the compact dual with hyperplane class \(H\)
has tangent Chern class \((1+H)^6/(1+2H)\).
Transferring to \(X\) sends \(H\) to \(-h\). The first four
Chern classes are therefore \(-4h,7h^2,-6h^3,3h^4\).
Finally, Riemann--Roch and proportionality identify
\(\chi(X,A^{\otimes t})\) with \(\chi(Q^4,\OO_{Q^4}(-t))\).
The quadric's hypersurface sequence gives
\[
 \binom{5-t}{5}-\binom{3-t}{5}
 =\frac{(t-1)(t-2)^2(t-3)}{12},
\]
where the binomial coefficients are polynomial in \(t\).
\end{proof}

The canonical fourth root pulls back to a fourth root on \(Y\).
In particular all four varieties are spin, since the mod-two
reduction of \(c_1(T_X)\) is the second Stiefel--Whitney class.

\subsection{The integral intersection ring}
\label{subsec:free-cohomology}

The second Chern classes of \(S\) and \(Q\) give a basis in the
middle degree. Their pairing reads off the integral coordinates
of any middle class.

\begin{proposition}\label{prop:free-cohomology}
For \(X=X_7,X'_7,X_3\), put \(e=c_2(S)\) and \(f=c_2(Q)\)
modulo torsion, and let \(p\in H^8(X,\Z)\) satisfy \(\int_Xp=1\).
There is a generator \(\gamma\in H^6(X,\Z)_{\mathrm{free}}\) such that
\[
 \begin{gathered}
 H^2(X,\Z)_{\mathrm{free}}=\Z h,\qquad
 H^4(X,\Z)_{\mathrm{free}}=\Z e\oplus\Z f,\qquad
 H^6(X,\Z)_{\mathrm{free}}=\Z\gamma,\\
 h^2=e+f,\qquad he=hf=\gamma,\qquad h\gamma=p,\qquad
 e^2=f^2=p,\qquad ef=0 .
 \end{gathered}
\]
Consequently \(H^*(X,\Z)_{\mathrm{free}}\simeq H^*(Q^4,\Z)\),
and the middle intersection form is positive definite.
\end{proposition}

\begin{proof}
Flatness of \(V\) gives \(c(V)=1\) in rational cohomology.
The identity \(c(S)c(Q)=1\) then gives \(h^2=e+f\) modulo
torsion. Schubert calculus on the compact dual and proportionality give
\[
 \int_X e^2=\int_X f^2=1,\qquad \int_X ef=0.
\]
Thus \(e,f\) are a basis over \(\Q\), and the coordinates of any free
integral class \(u\) in this basis are the integers \(\int_X ue\)
and \(\int_X uf\). This proves the integral assertion in degree four.
The class \(\gamma=he\) pairs to one with \(h\), so it generates
degree six by integral Poincar\'e duality modulo torsion. The
class \(hf\) pairs to one with \(h\) as well, and hence equals
\(\gamma\). The resulting products are those of the compact dual,
as in \eqref{eq:quadricring}.
\end{proof}

In Appendix~\ref{app:tower} we compute how the Betti and Hodge
numbers change when the level varies away from \(2\).

\begin{mainproof}{Theorem}{thm:construction}
The lattices and their Euler characteristics are given by
Propositions~\ref{prop:first-lattice}, \ref{prop:second-lattice}
and \ref{prop:common-cover}. Proposition~\ref{prop:three-distinct}
distinguishes the quotients and their commensurability classes.
Proposition~\ref{prop:betti} gives the Betti numbers of \(Q^4\),
and Corollary~\ref{cor:minimum-smooth} gives the minimum.
\end{mainproof}

\begin{mainproof}{Theorem}{thm:cohomology-intro}
Apply Propositions~\ref{prop:canonical-root} and
\ref{prop:free-cohomology}. The middle generators are Chern
classes of the descended tautological and quotient bundles.
\end{mainproof}

\section{Automorphisms of the constructed quotients}
\label{sec:automorphisms}

The construction gives automorphisms from the normalizers of the
two principal lattices. The finite actions, including that on the
common cyclic cover \(Z\), are read from local characters. To see
that these give every automorphism, we recover the defining local
vertices from the closures of the uniformizing lattices.

\subsection{Local vertices and the exact normalizers}
\label{subsec:exact-normalizers}

Write \(\mathbf U_r=\operatorname U(B,\tau_r)\), and for
\(p\ne2\) let \(K_{r,p}\) be the unitary stabilizer of the
lattice chosen in \S\ref{sec:arithmetic-datum}. Define
\[
 \widetilde N_r=\mathbf U_r(\Q)
     \cap\left(B_w^\times\times\prod_{p\ne2}K_{r,p}\right),
 \qquad N_r=\widetilde N_r/\{\pm\alpha^m:m\in\Z\}.
\]
The intersection uses the local identification
\(\mathbf U_r(\Q_2)\simeq B_w^\times\). The scalar subgroup
consists of the norm-one scalars that are units away from \(2\).

We record a fact about similitudes also used for the arithmetic
models in \S\ref{sec:rational-models}.

\begin{lemma}\label{lem:similitude-torsor}
If \(u\in\Q^\times\) and \(d_0\in\ell^\times\) satisfy
\(\Nm_{\ell/\Q}(d_0)=u^4\), there is a rational similitude of
\((B,\tau_r)\) with multiplier \(u\) and reduced norm \(d_0\).
\end{lemma}

\begin{proof}
The fibre of the multiplier and reduced-norm map is a torsor
under the simply connected group \(\mathbf G_r\). At a split
place, surjectivity of the local reduced norm supplies its points.
At a nonsplit finite place the algebra is split and a
four-dimensional Hermitian form and its multiple by \(u\) have
the same determinant class. A similitude of that multiplier
therefore exists. Its determinant can be adjusted by a unitary
element since the local \(H^1\) of the special unitary group is
trivial. At infinity the signature \((2,2)\) allows both signs of
the multiplier, and unitary determinants supply any phase. The
Hasse principle for simply connected groups now gives a rational
point of the fibre~\cite[Chapter~6]{PRbook}.
\end{proof}

\begin{proposition}\label{prop:exact-normalizers}
The full holomorphic normalizer of \(\bar\Lambda_r\) is \(N_r\).
The reduced norms on \(\widetilde N_7\) are
\(\{\pm\alpha^n:n\in\Z\}\), and those on \(\widetilde N_3\)
are \(\{\alpha^n:n\in\Z\}\). Consequently
\[
 N_7/\bar\Lambda_7\simeq C_4\times C_2,\qquad
 N_3/\bar\Lambda_3\simeq C_4 .
\]
\end{proposition}

\begin{proof}
Lift an element of the normalizer to a rational similitude \(g\)
of positive multiplier \(u\) by Lemma~\ref{lem:rational-commensurator}.
Put \(d_0=\Nrd(g)\). Conjugation by \(g\) normalizes
\(\Lambda_r\), since the rational scalar kernel of its projection
is \(\{\pm1\}\). Strong approximation gives the prescribed
parahorics as its local closures. Each parahoric determines
its vertex~\cite[Proposition~5.1.32]{BruhatTitsII}, so \(g\)
fixes all these vertices.

We first check that the valuation of \(d_0\) is divisible by
four at every place of \(\ell\) above an odd prime. At a split
prime the vertex specifies the homothety class of a rank-four
lattice. Its preservation gives the divisibility at one factor,
and \(\Nm_{\ell/\Q}(d_0)=u^4\) gives it at the other. At an
unramified nonsplit prime, the vertex is represented by a
self-dual lattice except at the non-quasi-split place \(3\)
for \(\mathbf G_3\).
There it is represented by the periodic chain of \(M_3\) and
\(M_3^\#\), with successive length differences \(1\) and \(3\).
The valuation of \(d_0\) is even by the norm identity, so \(g\)
cannot take \(M_3\) to the homothety class of \(M_3^\#\).
Thus at either type of unramified nonsplit vertex it preserves
the homothety class of the prescribed lattice, giving divisibility
by four. At the ramified prime \(7\), the norm identity already
gives divisibility by four.

Let \(n=v_w(d_0)\). The valuations of \(d_0\alpha^{-n}\) at both
places above \(2\) are divisible by four, since those of
\(\alpha\) are \(1,-1\) and \(v_w(d_0)+v_{\bar w}(d_0)=4v_2(u)\).
The class number of \(\ell\) is one and its units are
\(\{\pm1\}\). We may thus write \(d_0=\pm\alpha^n y^4\)
with \(y\in\ell^\times\). Taking norms gives \(u=\Nm_{\ell/\Q}(y)\)
because \(u>0\). The representative \(y^{-1}g\) is unitary.
It fixes the prescribed odd lattices. At the split primes
its first determinant is a unit, and at a nonsplit prime it fixes
the lattice homothety class and has unit determinant.
For the latter description we use the self-dual, almost self-dual
and modular lattices of \S\ref{sec:arithmetic-datum}, with the
vertex described by the corresponding lattice chain
\cite[Theorem~2.12 and \S3.9]{BruhatTitsUnitary}. At \(2\)
the group has a single vertex. This puts \(y^{-1}g\) in
\(\widetilde N_r\). Conversely these unitary representatives
preserve all the defining parahorics.

A reduced norm on \(\widetilde N_r\) has the form
\(\pm\alpha^n\) because it has field norm one and is a unit away
from \(2\). In the \(r=3\) model its residue at \(7\) is one,
since the stabilizer reduces into a symplectic group. As \(\alpha\)
reduces to one there, the sign must be positive.

Each permitted value occurs. At a split place use surjectivity of
the division-algebra reduced norm at \(2\) or scale a single
lattice vector at an odd prime. At a nonsplit finite place with
an integral orthogonal basis, scale a basis vector by the
prescribed norm-one unit. For the special lattice of \(\mathbf G_3\)
at \(7\), scale the vectors of a hyperbolic pair by
\(\beta^n,\bar\beta^{-n}\) to give determinant \(\alpha^n\).
A rational point of the required norm fibre exists by
Lemma~\ref{lem:similitude-torsor}. Strong approximation for
\(\mathbf G_r\) adjusts it into the indicated local stabilizers.
The reduced-norm-one subgroup is \(\Lambda_r\). The reduced norms
of the scalars are the powers of \(\alpha^4\), giving the
two quotients.
\end{proof}

\subsection{Finite quotients and the common cover}
\label{subsec:normalizer-quotients}

At the dyadic place the valuation acts on the residue of the
unit part by Frobenius. Together these give the order-five
and order-three factors in the finite actions.
At \(3\), the radical-line scalar records the additional information
needed to determine the order of the second factor for \(X_3\).

\begin{proposition}\label{prop:normalizer-quotients}
The lattices \(\Pi_7\) and \(\Pi_3\) are normal in \(N_7\) and
\(N_3\), with quotients
\[
 \begin{aligned}
  F_{20}&=\langle b,c\mid b^5=c^4=1,\ cbc^{-1}=b^2\rangle,\\
  H_{24}&=\langle a,t\mid a^3=t^8=1,\ tat^{-1}=a^{-1}\rangle .
 \end{aligned}
\]
Here \(b\) is the image of \(\zeta\), and the image of \(s=[j^2]\)
is \(c^2\). The reduced-norm valuation at \(w\) modulo four sends
\(c,t\) to one and \(b,a\) to zero.
\end{proposition}

\begin{proof}
For \(g\in\widetilde N_r\), put \(n=v_w(\Nrd(g))\) and let
\(\rho(g)\in\F_{16}^\times\) be the residue of \(g_wj^{-n}\).
The uniformizer \(j\) satisfies \(j^4=\alpha\) and acts on
the residue field by Frobenius. Consequently
\[
 \rho(gh)=\rho(g)\operatorname{Frob}^{\,n}\bigl(\rho(h)\bigr).
\]
Multiplying \(g\) by \(\pm\alpha^m\) changes \(n\) by \(4m\)
and leaves \(\rho(g)\) unchanged. These observations apply to
both involutions because they use the same dyadic algebra.

For \(N_7\), take \(\rho(g)\) modulo \(C_3\) and \(n\) modulo
four. This gives a homomorphism to \(C_5\rtimes_2 C_4\).
When \(n\equiv0\pmod4\), a scalar makes \(g\) a unit at \(w\),
and the condition on \(\rho\) is exactly \eqref{eq:first-kernel}.
The kernel is therefore \(\Pi_7\). The two coordinates are
generated by the image of \(\zeta\) and an element of valuation
one, which exists by Proposition~\ref{prop:exact-normalizers}.
This proves surjectivity. Take \(c\) with trivial residue and
valuation one in these coordinates. The representative \(j^2\)
has unit part \(1\) and
valuation two, so its image is \(c^2\).

For \(N_3\), take \(\rho(g)\) modulo \(C_5\).
At \(3\), the unitary group acts on the radical line of \(M_3/3M_3\)
by a norm-one scalar. For this, lift a generator of the radical
line to the last basis vector in \eqref{eq:three-hermitian-lattice}.
Its image under a unitary matrix has first three coordinates
divisible by three. Dividing its length by three and reducing
gives norm one for its last coordinate. Write the radical
scalar as \((\alpha\bmod3)^k\), where \(\alpha\bmod3\) has
order four since \(\alpha\bmod3=\delta\bmod3\). Instead of
\(n\bmod4\) use
\[
 \theta(g)=n-4k\bmod8 .
\]
The shift from a scalar \(\pm\alpha^m\) is \(4m-4(m+2e)\)
with \(e\in\{0,1\}\), so this character descends to \(N_3\).
It has the same parity as \(n\), so the two coordinates define
a homomorphism to \(C_3\rtimes_{-1}C_8\).

If \(\theta(g)=0\), we can first rescale to \(n=0\). Then the
radical scalar is \(1\) or \(-1\), and a scalar sign makes it
one. The condition \(\rho(g)\in C_5\) is the other defining
condition in \eqref{eq:second-kernel}, since in reduced norm one
the radical scalar is the inverse determinant of the
nondegenerate quotient. Thus the kernel is \(\Pi_3\).
Its index is \(4\cdot6=24\) by Proposition~\ref{prop:exact-normalizers}
and \eqref{eq:second-volumes}. The homomorphism is therefore
onto, and we take \(a\) to generate the residue \(C_3\)
and \(t\) to generate the \(C_8\) factor with \(\theta(t)=1\).
\end{proof}

The common cover has one more character. For
\(g\in\widetilde N_7\), write \(\Nrd(g)=\epsilon\alpha^n\)
with \(\epsilon\in\{\pm1\}\). The \emph{normalized sign}
\[
 \varepsilon([g])=\epsilon(-1)^n
\]
is well-defined on \(N_7\), because multiplying by a scalar
changes \(n\) by a multiple of four. On the unit representatives
of \(\Pi_7\) this is the reduced-norm sign, and its kernel is
\(\Pi_Y\). It is surjective there by
Lemma~\ref{lem:determinant-extension} and the joint residue and
sign map of \S\ref{sec:three-quotients}. The product of
\(\varepsilon\) with the quotient \(N_7\to F_{20}\) is therefore
surjective, with kernel \(\Pi_Y\). Writing \(d\) for the
nontrivial element of the second factor, we have
\begin{equation}\label{eq:common-cover-action}
 N_7/\Pi_Y\simeq L_Y=F_{20}\times\langle d\rangle,\qquad
 \Pi_7/\Pi_Y=\langle d\rangle,\qquad
 \Pi'_7/\Pi_Y=\langle c^2d\rangle .
\end{equation}
Indeed, \(s=[j^2]\) has image \(c^2\) and normalized
sign one. The two free involutions on \(Y\) are \(d\) and
\(c^2d\).

For \(Z\), retain the full residue in the homomorphism
\[
 [g]\longmapsto \bigl((\rho(g),n\bmod4),\varepsilon([g])\bigr)
 \quad\text{to}\quad
 (\F_{16}^\times\rtimes_2 C_4)\times C_2 .
\]
Here a generator of \(C_4\) acts on the residue field by
squaring. Reduction of the residue coordinate modulo \(C_3\)
gives \eqref{eq:common-cover-action}. On \(\Pi_Y\), where
the valuation and sign coordinates are trivial, the residue is
\(r_w\) of Proposition~\ref{prop:homology-quotients}. Its image
is \(C_3\). The homomorphism is therefore surjective with
kernel \(K\), and \(K\) is normal in \(N_7\).

\subsection{The full automorphism groups}

\begin{lemma}\label{lem:local-closure-normalizer}
Let \(\Pi\) be a finite-index subgroup of \(N_r\).
Suppose its closure in the local adjoint group contains
the image of \(P_{r,p}\) at each odd prime \(p\).
Then every holomorphic normalizer of \(\Pi\) lies in \(N_r\).
\end{lemma}

\begin{proof}
Let \(x_p\) be the vertex in the local building defining \(P_{r,p}\).
The image of this parahoric fixes just \(x_p\). Indeed, fixing
another point would force it to stabilize the initial direction
of the segment to that point. In the link of \(x_p\) the stabilizer
of that direction reduces into a proper parabolic
\cite[Proposition~5.1.32]{BruhatTitsII}, whereas \(P_{r,p}\)
surjects onto its reductive quotient.

A holomorphic normalizer \(g\) of \(\Pi\) commensurates
\(\bar\Lambda_r\), so it is rational and inner by
Lemma~\ref{lem:rational-commensurator}. At each odd prime it
normalizes the local closure of \(\Pi\). This closure fixes \(x_p\)
because \(\Pi\subset N_r\), and its fixed set is contained in that
of \(P_{r,p}\) by hypothesis. Thus \(g\) fixes \(x_p\).
At \(2\) there is just one vertex. Hence \(g\) preserves all
the defining parahorics and normalizes \(\bar\Lambda_r\).
Proposition~\ref{prop:exact-normalizers} puts \(g\) in \(N_r\).
\end{proof}

\begin{corollary}\label{cor:automorphisms}
The full holomorphic automorphism groups are
\[
 \begin{gathered}
  \Aut(X_7)\simeq F_{20},\qquad
  \Aut(X'_7)\simeq C_4,\qquad \Aut(X_3)\simeq H_{24},\\
  \Aut(Y)\simeq F_{20}\times C_2,\qquad
  \Aut(Z)\simeq (C_{15}\rtimes_2 C_4)\times C_2 .
 \end{gathered}
\]
In particular, \(\Aut(Z)\) has order \(120\).
\end{corollary}

\begin{proof}
For each of \(K,\Pi_Y,\Pi_7,\Pi'_7\) the closure hypothesis of
Lemma~\ref{lem:local-closure-normalizer} follows from \(K\).
It is the projective image of the subgroup of \(\Lambda_7\)
cut out by residue one at \(w\). Strong approximation therefore
gives the image of all of \(P_{7,p}\) in its closure at every odd
prime \(p\).

For \(\Pi_3\), strong approximation gives the image of \(P_{3,p}\)
at each odd prime \(p\ne3\), and at \(3\) it gives the image of
\(\ker\kappa_3\) in \(P_{3,3}\). This has the same adjoint image
as \(P_{3,3}\). Indeed, \(\ell_3\) contains the fourth roots of
unity, and a scalar of order four lies in \(P_{3,3}\) and acts on
the nondegenerate three-space with determinant of order four.
Thus one can multiply any element of \(P_{3,3}\) by a scalar to
impose \(\kappa_3=1\) without changing its adjoint image.

By Lemmas~\ref{lem:quotientnormalizer} and
\ref{lem:local-closure-normalizer}, the full automorphism
group of each quotient is induced by its normalizer in \(N_r\).
For the normal lattices the quotient is the automorphism group.
For \(\Pi'_7\), use \eqref{eq:common-cover-action}.
The normalizer of \(\langle c^2d\rangle\) in \(L_Y\) is the
centralizer of its generator. Since \(c^2\) inverts the
order-five factor, that centralizer is \(\langle c,d\rangle\).
Its quotient by \(\langle c^2d\rangle\) is cyclic of order four.
\end{proof}

\Needspace{10\baselineskip}
\section{Totally geodesic fake quadric surfaces}\label{sec:fixed-surfaces}

A positive plane meeting each of two orthogonal spaces of signature
\((1,1)\) in a line varies in a bidisk. This is how the involutions
of \(X_7\) produce surfaces. The same construction, with elements of
orders three and four, gives two surfaces on \(X_3\). The bound on the
Euler characteristic of a fixed locus gives their uniqueness, and
the middle intersection form determines how they meet.

Write \(s=c^2\) in \(F_{20}\) and put \(z=t^2\), \(w_3=t^4\)
in \(H_{24}\), with the identifications of
Proposition~\ref{prop:normalizer-quotients}. Let
\(D_{10}=\langle b,s\rangle\subset F_{20}\), the dihedral group of
order ten. As in the construction of the common cover, \(s\) also
denotes the projective class of \(j^2\).

\subsection{Fixed subdomains and Lefschetz numbers}

\begin{theorem}\label{thm:fixed-surfaces}
The fourfold \(X_7\) contains five smooth embedded totally geodesic
surfaces \(S_i\), one for each involution of \(F_{20}\).
The fixed locus of each involution consists of its surface and
two isolated points. The surfaces are mutually isomorphic, and
every pair meets transversely at the same two points.

On \(X_3\) there are smooth embedded totally geodesic surfaces
\(S_3,S_4\) with
\[
 \Fix(a)=S_3\sqcup\{P_+,P_-\},
 \qquad
 \Fix(z)=\Fix(w_3)=S_4\sqcup\{R_1,R_2\}.
\]
The two surfaces meet transversely at two points.

Every surface in these configurations is an irreducible arithmetic
bidisk quotient with \(p_g=q=0\), \(K_S^2=8\), and \(e(S)=4\).
Its class in \(H^4(X,\Z)/\mathrm{tors}\) is \(h^2\), where
\(h=c_1(A)\) for the fourth root \(A\) of \(K_X\) in
Proposition~\ref{prop:canonical-root}.
The invariant trace fields of the surface lattices are
\(\Q(\sqrt2)\) for the surfaces on \(X_7\), and
\(\Q(\sqrt{21})\), \(\Q(\sqrt7)\) for \(S_3,S_4\), respectively.
\end{theorem}

\begin{lemma}\label{lem:finite-lifting}
Let \(N\leq\Aut(D)^0\) be discrete and let \(\Pi\) be a torsion-free
normal subgroup such that \(X=\Pi\backslash D\) is compact with the
rational Betti numbers of \(Q^4\). Then \(N/\Pi\) is finite. For
\(\widetilde x\in D\) over \(x\in X\), the quotient map identifies
\(N_{\widetilde x}\) with \((N/\Pi)_x\).
Every element of \(N/\Pi\) lifts to an element of the same order in
\(N\), and every finite subgroup of \(N\) injects into \(N/\Pi\).
\end{lemma}

\begin{proof}
The index \([N:\Pi]\) is finite because \(\Pi\) has finite covolume.
The compact-dual classes span the cohomology of \(X\), as in
Proposition~\ref{prop:betti}, and \(N\) preserves their invariant
representatives. Hence every element of \(N/\Pi\) has topological
Lefschetz number \(e(X)=6\) and fixes a point.

The stabilizer of \(\widetilde x\) is finite, since \(N\) is discrete
and the point stabilizer in \(\Aut(D)^0\) is compact. Its intersection
with \(\Pi\) is trivial. Any representative of an automorphism fixing
\(x\) can be adjusted by \(\Pi\) to fix \(\widetilde x\). This proves
the stabilizer isomorphism and gives a lift of the same order at any
fixed point. The last assertion follows from the torsion-freeness of
\(\Pi\).
\end{proof}

We will also use the stabilizer isomorphism for a connected
component of a fixed locus. Given a lift of a point on that
component, the associated lift of the automorphism fixes every path
lifted from the component and starting at the chosen point. Thus
the connected fixed subdomain through that lift covers the component.

\begin{lemma}\label{lem:local-fixed-types}
The fixed loci of \(a,z,w_3\) on \(X_3\) and of an involution on
\(X_7\) have only isolated points and smooth bidisk components.
The eigenvalues on the normal bundle of a bidisk component are
\((\zeta_3,\zeta_3^{-1})\), \((i,-i)\), and \((-1,-1)\) for
\(a,z,w_3\), respectively, and \((-1,-1)\) for an involution on \(X_7\).
The automorphisms \(t\) on \(X_3\) and \(b,c\) on \(X_7\) each have
six fixed points, all isolated.
\end{lemma}

\begin{proof}
At a fixed point, use a projective lift of the same order and write
the reduced norm of its unitary representative as
\(\epsilon\alpha^n\). In \(N_3\) the sign \(\epsilon\) is one.
Changing the representative by a scalar changes \(n\) by a multiple
of four. By Proposition~\ref{prop:normalizer-quotients}, the
exponents modulo four of \(a,z,w_3\) are \(0,2,0\), and that of an
involution in \(F_{20}\) is two.

For \(a\) one may take \(n=0\) and then choose the sign of the lift
so that its cube is one. The minimal polynomial is \(T^2+T+1\),
and the reduced characteristic polynomial is its square.
For \(z\), a representative \(u\) of reduced norm \(\alpha^2\)
satisfies \(u^4=\pm\alpha^2\). The positive sign would imply
\(u^2=\pm\alpha\) in the division algebra and contradict the
projective order four. Since \(\beta^2=2\alpha\),
\[
 T^4+\alpha^2=(T^2+\beta T+\alpha)(T^2-\beta T+\alpha).
\]
The two factors are irreducible over \(\ell\), since both have
discriminant \(-\beta^2\). The minimal polynomial is one of the
two quadratics, and its eigenvalue ratio is \(i\) or \(-i\).
For \(w_3\) a lift of reduced norm one has square \(-1\).
For an involution on \(X_7\) we can arrange \(n=2\), in which case
the square of the lift is \(\pm\alpha\).
These lifts also have irreducible quadratic minimal polynomial,
with ratio of eigenvalues \(-1\).

In each quadratic case the two orthogonal eigenspaces have dimension
two. If one is positive definite and the other negative definite,
the fixed domain is a point. Otherwise both have signature \((1,1)\),
and the invariant positive planes are sums of one positive line
from each eigenspace. This gives the bidisk. The normal eigenvalues
come from the homomorphisms between distinct eigenspaces in
\(T_WD=\Hom(W,W^\perp)\).

For \(t\) and \(c\) the exponent \(n\) is odd. A lift generating
an extension of degree \(d\) over \(\ell\) has reduced norm equal
to the \((4/d)\)-th power of its field norm. Thus \(d=4\).
For \(b\) we can choose a representative of order five, whose
minimal polynomial is \(\Phi_5\). In all three cases there are
four distinct eigenlines, of which the positive two span the
unique fixed positive plane. An isolated fixed point of a
finite-order holomorphic automorphism has local index one.
The Lefschetz number six therefore counts the fixed points.
\end{proof}

\subsection{The surface configurations and their arithmetic}
\label{subsec:surface-count}

We first compute how much a bidisk contributes to the Lefschetz
number. For a compact bidisk component \(S\), pass to a finite
\'etale cover whose lattice preserves the two factors. The flat
bundle \(V\) of \eqref{eq:tautological-sequence} splits there into
the rank-two bundles corresponding to the two eigenspaces. Let
\(x_i\) be the first Chern class of the positive tautological
line in the \(i\)-th eigenspace. Its invariant curvature comes
from the \(i\)-th disk, so \(x_i^2=0\). The two quotient lines have
first Chern classes \(-x_1,-x_2\) by flatness. The tangent line
bundles therefore have first Chern classes \(-2x_1,-2x_2\),
and the two normal line bundles each have first Chern class
\(-x_1-x_2\).

Writing \(u=h|_S\), its pullback is \(x_1+x_2\). In rational
cohomology on \(S\) we obtain
\[
 c_1(T_S)=-2u,\qquad c_2(T_S)=2u^2,\qquad
 c_1(N_{S/X})=-2u,\qquad c_2(N_{S/X})=u^2.
\]
Noether's formula gives \(\chi(\OO_S)=\frac12\int_Su^2\) and
\(e(S)=4\chi(\OO_S)\). This is a positive multiple of four,
since \(h\) is ample. For a finite-order holomorphic automorphism
the contribution of a fixed component to the topological Lefschetz
number is its Euler characteristic. Indeed, the normal contribution
has positive sign, since \(1-dg\) on the normal space is invertible
and complex linear. It follows that once there is a bidisk
component, there is exactly one, with \(e(S)=4\) and two isolated
points in the rest of the fixed locus.

The holomorphic Lefschetz formula supplies another count in the
isolated case. Since \(H^q(X,\OO_X)=0\) for \(q>0\) by
Proposition~\ref{prop:betti}, the local terms
\(1/\det(1-dg_x)\) for an automorphism \(g\) with isolated fixed
points sum to one.

The projective subgroup \(\langle[\zeta_5],[j^2]\rangle\) of
\(N_7\) maps isomorphically to \(D_{10}\) on \(X_7\).
We call it the marked dihedral subgroup. Choose a point
\(\widetilde P\in D\) fixed by it, using the fixed-point
theorem for complete simply connected spaces of nonpositive
curvature. At \(\widetilde P\) the positive and negative
planes are each sums of an inverse pair of \(\zeta_5\)-eigenlines,
since \(j^2\) preserves the planes and exchanges the lines in each
pair. The two eigenspaces of \(j^2\) thus have signature \((1,1)\),
so its fixed subdomain through \(\widetilde P\) is a bidisk,
which we call the marked bidisk. The five involutions of
\(F_{20}\) are conjugate and give the five surfaces on \(X_7\).

On \(X_3\), if \(a\) had only isolated fixed points, its tangent
eigenvalues would be all \(\zeta_3\) or all \(\zeta_3^{-1}\)
at each point, according to which eigenspace is positive.
The two possible local terms are
\((1-\zeta_3^{\pm1})^{-4}=\zeta_3^{\pm1}/9\), both with
negative real part. This contradicts the holomorphic Lefschetz
formula, so the surface \(S_3\) exists. The element \(t\) conjugates
\(a\) to \(a^{-1}\), which interchanges the two isolated
eigenplane types. The cube-one normalization of the lift is
unique, so this interchange also holds for the eigenplane types
computed upstairs. Thus \(t\) exchanges the two isolated \(a\)-fixed
points, and \(z=t^2\) fixes both.

At a simultaneous fixed point of \(a,z\), their lifts commute
projectively. Normalize the lift of \(a\) to have cube one.
The scalar of the commutator has cube one and lies in \(\ell\),
so the lifts commute. Their quadratic fields
\(\ell(\zeta_3)\) and \(\ell(i)\) generate a quartic field.
Thus there are four distinct joint eigenlines. At either isolated
\(a\)-fixed point the positive plane is a full \(a\)-eigenspace and
contains one line of each \(z\)-eigenvalue. This gives the bidisk
\(S_4\) through both \(P_+\) and \(P_-\). Squaring a lift of \(z\)
does not change its eigenspaces, since the eigenvalue ratio is
\(\pm i\). Hence at every \(z\)-fixed point the local fixed sets of
\(z\) and \(w_3\) coincide. Both automorphisms have one bidisk
component and two isolated points by the same count, so their
fixed loci are equal.

\subsubsection*{The fields and the surface invariants.}

Let \(g\) be a lift fixing a bidisk. Its centralizer in \(B\) is a
quaternion algebra \(C\) over \(E=\ell(g)\). The unitary involution
restricts to complex conjugation on the CM field \(E\). If \(F\)
is its fixed field and \(*\) is the canonical quaternion involution,
the fixed algebra of \(\tau_r\circ *\) is a quaternion algebra
\(D_F\) over \(F\). Its norm-one group, by restriction of scalars, is the
derived group of the unitary centralizer. It acts on the two disks
through its two noncompact real factors.

The surface group comes from this centralizer. Indeed, a lattice
element preserving the bidisk conjugates the projective lift
of the given automorphism to another lift fixing that bidisk
pointwise. By Lemma~\ref{lem:finite-lifting}, the two lifts agree.
Conversely, the intersection of the given congruence lattice with
the derived group of the centralizer has arithmetic image acting
on the bidisk. This image is a lattice and has finite index in the
surface group, which acts discretely on the same domain. At each
real place of \(F\) the derived group is split, by the signature
\((1,1)\) of its eigenspace. Strong approximation, with one of the
two noncompact real places omitted, gives density of the projection
of the arithmetic lattice to the other real factor
\cite[Chapter~7]{PRbook}. Thus the surface group is irreducible.

For \(a\) we have \(E=\ell(\zeta_3)\), whose real field is
\(\Q(\sqrt{21})\). For \(z\) and \(w_3\) we have \(E=\ell(i)\)
and \(F=\Q(\sqrt7)\). For the involution \(s=[v]\) on \(X_7\),
put \(v=j^2\) and \(s_0=\beta/v\). Then \(s_0^2=2\) and
\(\tau_7(s_0)=s_0\), so \(F=\Q(\sqrt2)\).

The invariant trace field is generated by the adjoint traces in
either projection of the factor-preserving surface lattice. A lift
preserving both factors preserves the two eigenspaces and hence
centralizes \(g\). Its conjugation commutes with \(\tau_r\) and
\(*\), so it acts \(F\)-linearly on the trace-zero subspace of \(D_F\).
The adjoint traces in the two factors are the two real embeddings of
its trace on this subspace. If all those traces were rational, the
two adjoint characters would agree on the lattice, hence on the
whole product by Borel density. Since they differ on the product and
\(F\) is quadratic, the traces generate \(F\). The same argument
applies to every finite-index subgroup.

On \(X_3\) the surface groups preserve the two disk factors.
Indeed, the reduced trace of a normalized lift of \(a\) or
\(z\) is nonzero, by its quadratic minimal polynomial in
Lemma~\ref{lem:local-fixed-types}. Conjugating the lift to a
scalar multiple of itself must preserve the trace, so the
scalar is one. The same argument applies to a lift of \(t\)
preserving the bidisk of \(z\), since \(t\) and \(z\) commute
projectively.

Matsushima--Shimura~\cite{MatsushimaShimura} gives \(H^1(S,\Q)=0\)
for these irreducible bidisk quotients. See also
\cite[Theorem~1.1]{AgasheEldredge}. If the surface
group exchanges the factors, apply the vanishing on its
factor-preserving cover and use injectivity of pullback. Hence
\(q=0\), and \(\chi(\OO_S)=1\) gives \(p_g=0\).
The tangent formulas above give \(K_S^2=8\). Thus each surface is
a fake quadric.

\begin{proposition}[Quaternion discriminants]\label{prop:surface-quaternion-types}
Write \(\mathfrak D_F\) for the finite reduced discriminant of
\(D_F\) and \(d_F\) for the discriminant of \(F\).
For the surfaces in Theorem~\ref{thm:fixed-surfaces}, the pairs
\((d_F,N_{F/\Q}(\mathfrak D_F))\) are
\[
 \begin{array}{c|c|c}
 \text{Surfaces}&F&(d_F,N_{F/\Q}(\mathfrak D_F))\\
 \hline
 \text{Five surfaces on }X_7 &\Q(\sqrt2)& (8,14)\\
 S_3&\Q(\sqrt{21})&(21,12)\\
 S_4&\Q(\sqrt7)&(28,6).
 \end{array}
\]
These identify the three commensurability classes in the list
of Linowitz, Stover and Voight~\cite[Table~1]{LSVfakequadrics}.
\end{proposition}

\begin{proof}
The scalar extension of \(D_F\) to \(E=F\ell\) is the
centralizer \(C_B(E)\), whose Brauer class is the restriction
of \([B]\) to \(E\). Each field \(F\) has a unique dyadic place
and \(E/F\) splits there, since \(2\) splits in \(\ell\).
The local extension from \(\ell\) to \(E\) above \(2\) has
degree two, so the invariant of \(C_B(E)\) is \(1/2\).
Thus \(D_F\) ramifies at the dyadic place of \(F\). At an odd
place split in \(E/F\) it splits, since \(B\) is split at all
odd places of \(\ell\). The two real places split by the
bidisk signatures.

For \(F=\Q(s_0)\) with \(s_0=\beta/v\) and \(v=j^2\), the symbol of
\(D_F\) is \((-35,3+s_0^{-1})_F\). Indeed, the two elements
\(I=\sqrt{-7}\sqrt5\) and \(J=j+(\tau_7\circ *)(j)\) lie
in the fixed algebra and anticommute. The identities for
\(\varphi\) in \S\ref{sec:arithmetic-datum} give
\[
 I^2=-35,\qquad
 J=j+\varphi^2j^{-1},\qquad
 J^2=v+v^{-1}+\varphi^2+\varphi^{-2}=3+s_0^{-1}.
\]
The second entry reduces to \(5\) and \(1\) at the two primes
\(\mathfrak p_-=(3+s_0)\) and \(\mathfrak p_+=(3-s_0)\)
over \(7\), respectively. Since the first entry has valuation
one at both primes, the odd local symbol gives ramification
at \(\mathfrak p_-\) and splitting at \(\mathfrak p_+\).
As \(N_{F/\Q}(3+s_0^{-1})=17/2\), the only other odd
places to consider lie above \(5\) and \(17\). At \(5\) the
second entry is a residue square, since \(5\) is inert in \(F\)
and the residue norm is \(1\). At \(17\) the first entry
reduces to the square \(-1\). Thus the discriminant is
\((s_0)\mathfrak p_-\), of norm \(14\).

For the two surfaces on \(X_3\), let \(p\) be odd and different
from \(3,7\). If \(E/F\) is locally nonsplit, then
\(\ell_p/\Q_p\) is unramified quadratic and \(p\) splits in
\(F\), since there is just one unramified quadratic extension
of \(\Q_p\). The two eigenvalues of a lift of \(a\) or \(z\)
then lie in \(\ell_p\). Their quadratic polynomials from
Lemma~\ref{lem:local-fixed-types} have unit discriminants
\(-3\) and \(-\beta^2\), respectively. The eigenprojectors are
integral because the roots have distinct residues. They are
self-adjoint because the unitary involution preserves both
factors of \(E\otimes_{\Q}\Q_p\simeq\ell_p\times\ell_p\). Thus
they split the ambient self-dual lattice into two orthogonal
rank-two self-dual Hermitian lattices. A binary Hermitian
space over an unramified quadratic extension is hyperbolic
when its determinant has even valuation. This gives splitting
at all these odd places.

For \(S_3\), the prime over \(7\) splits in \(E/F\), since
\(-3\) is a square in \(\Q_7\). Hilbert reciprocity now
forces ramification at the unique prime above \(3\). Its
norm is \(3\), and the dyadic prime has norm \(4\).

For \(S_4\), the prime \(3\) splits in \(F=\Q(\sqrt7)\) and
is inert in \(\ell\), so the eigenprojectors are again self-adjoint.
The two eigenvalues of \(z\) still have distinct residues
in \(\ell_3\), since \(i\in\ell_3\) and \(\beta\) is a unit
there. Their projectors split the lattice \(M_3\) of
\eqref{eq:three-hermitian-lattice}. The two orthogonal
summands have dual-quotient lengths summing to one, so exactly
one Hermitian summand has odd determinant valuation. Thus
exactly one of the two primes above \(3\) ramifies. The dyadic
prime has norm \(2\). Hilbert reciprocity forces splitting at the
only remaining possible place, the prime above \(7\). This
gives discriminant norm \(6\).

In the first and third rows, the two choices of prime over \(7\)
and \(3\), respectively, are Galois conjugate. They give the same
commensurability class after interchanging the two disk factors.
\end{proof}

\subsection{Middle classes and transverse intersections}
\label{subsec:fixed-incidence}

\begin{lemma}\label{lem:surface-class}
For every fixed bidisk surface above, the class of \(S\) equals
\(h^2\) in \(H^4(X,\Z)/\mathrm{tors}\). Moreover
\[
 A^2\cdot S=S^2=2,\qquad c_1(K_S)=2h|_S
 \quad\text{in }H^2(S,\Q).
\]
\end{lemma}

\begin{proof}
We have \(\int_S(h|_S)^2=2\chi(\OO_S)=2\) and
\(c_2(N_{S/X})=(h|_S)^2\). Thus \([S]\) and \(h^2\) have
square two and pair to two. Their difference has square zero
in the positive definite middle intersection form of
Proposition~\ref{prop:free-cohomology}. Hence the classes agree
modulo torsion. The formula for \(c_1(K_S)\) is the negative
of the tangent formula above.
\end{proof}

On \(X_3\), at an intersection point of \(S_3\) and \(S_4\)
the lifts of \(a,z\) have four distinct joint eigenlines as
above. Hence \(\Hom(W,W^\perp)\) has no common fixed tangent
direction. The two surfaces are transverse, and their intersection
number is \(\int_{X_3}h^4=2\). They therefore meet at two points.

The Lefschetz number on an individual surface will also determine
some simultaneous fixed points. If the lattice preserves the disk
factors, the two area classes descend. Their squares are zero
and their mutual product is positive, so they span \(H^2(S,\R)\),
which has rank two. An automorphism preserving the disk factors
then has Lefschetz number four on \(S\), and one interchanging them
has Lefschetz number two.

On \(S_3\), the element \(t\) interchanges the disk factors because
it conjugates \(a\) to \(a^{-1}\). It has two fixed points on \(S_3\),
both isolated, and it exchanges \(P_+,P_-\). The two fixed points
on \(S_3\) are fixed by all of \(H_{24}\). At a lift of either point,
\(t\) exchanges the \(a\)-eigenlines in each sign plane. The square
\(z\) is scalar on each of these planes, with distinct scalars since
its projective order is four. Therefore the two \(H_{24}\)-fixed
points are precisely \(R_1,R_2\), the isolated points of \(z\)
and \(w_3\). Lifting either gives a geometric splitting
\(N_3\simeq\Pi_3\rtimes H_{24}\).

On \(X_7\), any point fixed by \(D_{10}\) lies on all the
involution-fixed surfaces, by the same eigenplane argument used
for the marked \(D_{10}\). To apply it to the point stabilizer,
normalize the lift of \(b\) to have fifth power one. Any scalar
in the conjugation relation with an involution then has fifth
power one in \(\ell\), so the relation in the lift is exact.
Conversely, two distinct involutions generate \(D_{10}\), so
a common point of their surfaces is fixed by \(D_{10}\).
The tangent spaces of the two surfaces have zero intersection,
since a common fixed direction would be fixed by \(b\).
The class calculation gives two transverse intersections, which
are consequently the same two points for every pair.

There are no \(F_{20}\)-fixed points. At such a point the lift
of \(c\) would cycle the four eigenlines of the normalized lift of
\(b\), and hence could not preserve the positive plane. For the
normalized lift, exact conjugation follows again because a
scalar in the relation has fifth power one. It follows that the
six \(b\)-fixed points form one orbit of size two with stabilizer
\(D_{10}\) and one of size four with stabilizer \(C_5\).

The positive eigenplanes at the two points of the first orbit
are the two inverse pairs. At an inverse pair the four tangent
eigenvalues of \(b\) are all the primitive fifth roots. The local
term of the holomorphic Lefschetz formula is
therefore \(1/\Phi_5(1)=1/5\). Thus some point of the other orbit
has a non-inverse pair, since the six terms sum to one.
The order-four action on the eigenvalues permutes the four
non-inverse pairs transitively, so all four occur.
This completes the proof of
Theorem~\ref{thm:fixed-surfaces}.

\subsection{The arrangement on the common double cover}
\label{sec:shared-arrangement}

To lift all five surfaces compatibly, we use the determinant
character on the stabilizer of one bidisk. Its value is controlled
by the quaternion algebra of the surface.

\begin{lemma}\label{lem:surface-character}
Let \(P\leq N_7\) be the stabilizer of the marked bidisk fixed by
\([v]=[j^2]\). Every element of \(P\) preserves the two disk factors.
For a unitary representative \(g\) of an element of \(P\), write
\(\Nrd_{B/\ell}(g)=\epsilon\alpha^n\). Then
\(\epsilon=(-1)^n\). In particular the determinant character on
\(P\cap\Pi_7\) is trivial.
\end{lemma}

\begin{proof}
Set \(s_0=\beta/v\), \(F=\Q(s_0)\), and \(E=\ell F\), in the
original cyclic model of \S\ref{sec:arithmetic-datum}. The
centralizer \(C=Z_B(v)\) is a quaternion algebra over \(E\).
By Proposition~\ref{prop:surface-quaternion-types}, the quaternion
algebra \(D_F\) fixed by \(\tau_7\circ *\) ramifies at
\(\mathfrak p_-=(3+s_0)\) over \(7\) and splits at the
conjugate prime \(\mathfrak p_+=(3-s_0)\).

The pointwise stabilizer of the marked bidisk is \(\langle[v]\rangle\).
It embeds in \(F_{20}\), and it has no element of order four or
five, by Lemma~\ref{lem:local-fixed-types}. Two distinct involutions
would generate a subgroup containing an element of order five.
Any element of \(P\) thus normalizes \(\langle[v]\rangle\).
A unitary representative conjugates \(v\) to \(v\) or to \(-v\),
since \(v^2=\alpha\). The latter would induce the nontrivial
automorphism of \(F\) and interchange \(\mathfrak p_-\) and
\(\mathfrak p_+\). Conjugation by the unitary representative
respects \(\tau_7\) and the canonical involution on \(C\), and
therefore preserves the ramification set of \(D_F\).
It follows that every representative centralizes \(v\) and
preserves the disk factors.

Put \(d_g=\Nrd_{C/E}(g)\). It has norm one from \(E\) to \(F\)
and is a unit away from two, since \(g,g^{-1}\) preserve the
odd local lattices. The two dyadic primes of \(E\) are exchanged
by the involution and \(v\) has valuations \(1,-1\) there.
Consequently \(d_g/v^m\) is a norm-one global unit for some
\(m\in\Z\). All its conjugates have absolute value one, so it is
a root of unity. The only roots of unity in the biquadratic
field \(E=\Q(\sqrt{-7},\sqrt2)\) are \(1,-1\). Thus
\[
 d_g=\pm v^m,\qquad
 \Nrd_{B/\ell}(g)=N_{E/\ell}(d_g)=(-\alpha)^m.
\]
This proves the formula. For an element of \(P\cap\Pi_7\) the
unit representative has \(n=0\), giving the last assertion.
\end{proof}

\begin{proposition}\label{prop:shared-arrangement}
Let \(p:Y\to X_7\) and \(p':Y\to X'_7\) be the two covering maps.
The inverse image under \(p\) of the reduced union \(Z_7=\bigcup_iS_i\)
is a disjoint union of two connected reduced arrangements
\(Z_+\sqcup Z_-\). Each contains five surfaces meeting pairwise
transversely at two common points. Both deck involutions exchange
the two arrangements.

Consequently \(X'_7\) contains a reduced arrangement \(Z'_7\) of
five smooth embedded totally geodesic fake quadric surfaces, and
the covering maps give isomorphisms
\[
 Z_7\xleftarrow{\ \sim\ }Z_+\xrightarrow{\ \sim\ }Z'_7.
\]
Each surface in \(Z'_7\) has class \((h')^2\) in
\(H^4(X'_7,\Z)/\mathrm{tors}\), where \(h'=c_1(A')\) for a fourth
root \(A'\) of \(K_{X'_7}\).
\end{proposition}

\begin{proof}
Use \(L_Y=F_{20}\times\langle d\rangle\) from
\eqref{eq:common-cover-action}, with \(F_{20}\) the subgroup
of normalized sign one. The deck involutions are \(d\) and
\(c^2d\). By Lemma~\ref{lem:surface-character}, the restriction
of \(p\) to the surface of \(s\) has trivial monodromy, so that
surface has two disjoint lifts. The image \(\widehat P\) of the
chosen fixed point \(\widetilde P\) on \(Y\) lies on the component
\(\widehat S\) of the inverse
image of the surface of \(s\) coming from its fixed bidisk.

The stabilizer of \(\widehat P\) injects into the stabilizer
\(D_{10}\) of its image on \(X_7\), since \(d\) is free.
The marked \(D_{10}\) has normalized sign one and realizes
that stabilizer. Hence the \(F_{20}\)-orbit of \(\widehat P\)
selects one lift of each of the two common points.

An element stabilizing \(\widehat S\) has a representative
preserving the chosen bidisk in \(D\), after adjustment
by \(\Pi_Y\). By Lemma~\ref{lem:surface-character} it then has
normalized sign one. Downstairs, the stabilizer of the surface
is \(\langle c\rangle\), the centralizer of \(s\) in \(F_{20}\).
Indeed, the surface is the unique positive-dimensional component
of \(\Fix(s)\), and two distinct involutions have distinct
surfaces. Each element of \(\langle c\rangle\) permutes the two
surface lifts, so of its two preimages in \(L_Y\) exactly one
preserves \(\widehat S\). The stabilizer of \(\widehat S\)
is therefore \(\langle c\rangle\) in the sign-one factor. Since \(c\)
exchanges the two common points downstairs, \(\widehat S\)
contains both selected lifts. The \(F_{20}\)-orbit of
\(\widehat S\) now selects one lift for each of the five surfaces,
all passing through the same two selected points.

Let \(Z_+\) be the reduced union of these lifts and set
\(Z_-=dZ_+\). At the two common points they lie on disjoint
orbits of point lifts. Away from the common points the
surfaces in the base are disjoint and the two components
over each surface lie on different sheets. Thus the reduced
inverse image is \(Z_+\sqcup Z_-\). Both \(d\) and \(c^2d\)
exchange the two closed pieces. Each restriction of the
covering maps is therefore an isomorphism onto the
corresponding reduced image, by descent of the invariant
closed union along the finite \'etale quotient.

Both canonical classes pull back to \(c_1(K_Y)\), so
\(p^*h=(p')^*h'\) in rational cohomology.
A surface on \(X'_7\) obtained from \(Z_+\) thus pairs to
two with \((h')^2\). Its normal self-intersection is also
two, because the covering maps are \'etale and identify the
normal bundles with that on \(Y\). The positive definite
middle pairing gives the asserted class, just as in
Lemma~\ref{lem:surface-class}.
\end{proof}

\begin{corollary}\label{cor:formal-arrangements}
The pairs \((X_7,Z_7)\) and \((X'_7,Z'_7)\) have a common
\'etale neighborhood and isomorphic formal completions.
\end{corollary}

\begin{proof}
Take \(U=Y\setminus Z_-\). Both covering maps restrict to
\'etale maps on \(U\), and each pulls back its reduced
arrangement to \(Z_+\) isomorphically. An \'etale map
inducing an isomorphism on the specified closed subschemes
induces an isomorphism on the formal completions along them.
\end{proof}

\subsection{Point stabilizers and maximal finite subgroups}

Every finite subgroup of \(N_r\) fixes a point of \(D\), so it
is contained in a point stabilizer. The fixed surfaces allow us
to recognize the maximal ones and distinguish their conjugacy
classes inside the normalizers. A point stabilizer fixing a unique
point is maximal, and two such stabilizers are conjugate precisely
when their fixed points lie in the same orbit.

\begin{proposition}\label{prop:finite-stabilizers}
In the normalizers \(N_7,N_3\) of \S\ref{subsec:exact-normalizers},
the maximal finite subgroups, counted up to conjugacy in the
respective normalizer, are as follows.
\[
\begin{array}{c|ccc|ccc}
 &\multicolumn{3}{c|}{N_7}&\multicolumn{3}{c}{N_3}\\
 \text{type}&D_{10}&C_5&C_4&H_{24}&C_{12}&C_8\\ \hline
 \text{number of classes}&1&1&6&2&2&4
\end{array}
\]
\end{proposition}

\begin{proof}
For \(N_7\), the two orbits of \(b\)-fixed points give the
classes \(D_{10}\) and \(C_5\). Each stabilizer fixes a unique
point of \(D\) by Lemma~\ref{lem:local-fixed-types}.
The other possible nontrivial stabilizer types are \(C_2\) and
\(C_4\), since \(F_{20}\) fixes no point.

The automorphism \(c\) preserves the surface \(S\) of \(c^2\).
Its lift preserves the disk factors by
Lemma~\ref{lem:surface-character}, as does the surface
lattice. Thus \(c\) has Lefschetz number four on \(S\) and
has four of its six isolated fixed points there. Its other
two fixed points are the two isolated \(c^2\)-fixed points.
An involution fixing an isolated point upstairs therefore
extends to a \(C_4\) at that point. An involution fixing a
bidisk extends to a \(D_{10}\) after lifting either common
intersection point to the bidisk. This leaves \(C_4\) as the
only remaining maximal type. Since \(C_4\) is self-normalizing
in \(F_{20}\), and the lift of a generator fixes a unique point
of \(D\), each of the six fixed points of \(c\) gives a
different conjugacy class.

For \(N_3\), every proper subgroup of \(H_{24}\) is cyclic.
The maximal proper subgroups are \(C_{12}=\langle a,z\rangle\)
and the three conjugates of \(C_8=\langle t\rangle\).
The points \(R_1,R_2\) fixed by \(H_{24}\) give its two
conjugacy classes upstairs. The common fixed locus of \(a,z\) is
\[
 (S_3\cap S_4)\ \sqcup\ \{P_+,P_-\}\ \sqcup\ \{R_1,R_2\}.
\]
The first two pairs each form one orbit with stabilizer \(C_{12}\).
A lift of \(C_{12}\) fixes a unique point of \(D\), since the
commuting lifts of \(a,z\) have four distinct joint eigenlines.
This gives two maximal classes of that type.

Of the six fixed points of \(t\), the two isolated points of
\(z=t^2\) are \(R_1,R_2\), and the other four lie on \(S_4\).
Their stabilizer is \(C_8\). It is self-normalizing, and a lift
of \(t\) fixes a unique point of \(D\), giving four further
maximal classes.

It remains to account for the smaller cyclic subgroups in \(N_3\).
A lift of \(a\) fixes a bidisk over \(S_3\) or a point over
\(P_+,P_-\). In the first case it lies in an \(H_{24}\) by
lifting one of the two \(H_{24}\)-fixed points on \(S_3\).
In the second it lies in a \(C_{12}\). A lift of \(z\) fixes a
bidisk over \(S_4\), on which one can lift a point of
\(S_3\cap S_4\), or a point over \(R_1,R_2\). It therefore lies
in a \(C_{12}\) or an \(H_{24}\). The equality
\(\Fix(w_3)=\Fix(z)\) extends a lift of an involution to order
four. Finally, a point fixed by an element of order six is
fixed by both \(a\) and \(w_3\), and hence by \(a\) and \(z\).
Its point stabilizer contains \(C_{12}\).
\end{proof}

In particular, the orders of finite-order elements of \(N_7\)
are \(1,2,4,5\), and those of \(N_3\) are \(1,2,3,4,6,8,12\).

\subsection{Other totally geodesic subvarieties}
\label{subsec:geodesic-obstructions}

The division algebra that produces the bidisk surfaces also
obstructs two other types of complex subdomains. The relevant
invariant of a genus-two Siegel domain is an alternating form,
and that of a two-ball is an invariant line.

\begin{proposition}\label{prop:geodesic-obstructions}
In each of the three fourfolds, and in every finite \'etale
cover of one of them, there is no compact immersed totally
geodesic complex hypersurface and no compact immersed totally
geodesic two-ball quotient. Every compact immersed totally
geodesic complex surface is uniformized by a bidisk. Each
cover contains an embedded compact bidisk quotient obtained
by pulling back one of the fixed surfaces.
\end{proposition}

\begin{proof}
We first identify the possible complex hypersurface domain.
At a point of \(D\), the isotropy group puts its tangent
hyperplane in \(M_2(\C)\) in the form \(aZ_{11}+bZ_{22}=0\),
where \(a,b\geq 0\) and \((a,b)\ne(0,0)\). A totally geodesic
complex tangent subspace is closed under the Hermitian
triple product \(\{X,Y,Z\}=XY^*Z+ZY^*X\).
Taking \(X=E_{12}\), \(Z=E_{21}\) and \(Y=\operatorname{diag}(b,-a)\)
gives \(\operatorname{diag}(-a,b)\). Hence \(a=b\).
Multiplication by the standard alternating matrix identifies
the hyperplane with the symmetric matrices. Its domain is
the genus-two Siegel domain, of type \(C_2\) on the irreducible
standard four-space. For a two-ball the transvection group has
type \(A_2\). Its nontrivial representation on the standard
four-space is \(3\oplus 1\) or the dual, since the two
representations of dimension three are the only nontrivial
irreducible representations of type \(A_2\) of dimension at
most four.

Suppose a compact quotient of one of these domains immerses
totally geodesically. Its lattice lies in the same rational
adjoint group as the ambient lattice, also after any finite
\'etale cover. This follows by lifting to the universal cover,
where the totally geodesic immersion is the inclusion of a
symmetric subdomain. The lattice normalizes its transvection
group. By Borel density its real Zariski closure has that
group as a noncompact derived factor. The connected centralizer
is a torus in type \(A_2\) and trivial in type \(C_2\), by the
representations just described. Thus the connected derived
group of the closure is exactly the transvection group.
Taking the Zariski closure of the rational lattice and then
its connected derived group gives a rational subgroup. We
use its simply connected preimage in \(\mathbf G_r\) and
extend scalars to \(\ell\).

In type \(C_2\) the alternating form on the split four-space is
unique up to scalar. The adjoint involution defined by the form
on \(B_{\bar\ell}\) is therefore Galois invariant and descends to
\(B\). This implies \(2[B]=0\), which contradicts the local
invariant of order four in Lemma~\ref{lem:division-algebra}.
In type \(A_2\) there is a unique invariant line. The right
ideal of endomorphisms with image in this line is Galois
invariant and descends to a nonzero proper right ideal of \(B\).
This is impossible for a division algebra.

A complex totally geodesic symmetric surface has no Euclidean
factor, since \(D\) has strictly negative holomorphic
sectional curvature. The two-ball is the only irreducible
Hermitian symmetric domain of noncompact type in dimension
two. The reducible case is the bidisk. Pulling back an embedded
surface from Theorem~\ref{thm:fixed-surfaces} or
Proposition~\ref{prop:shared-arrangement} gives a nonempty
smooth union of compact totally geodesic bidisk quotients in
every cover, as asserted.
\end{proof}

\begin{mainproof}{Theorem}{thm:surfaces-intro}
Theorem~\ref{thm:fixed-surfaces} gives the surfaces on \(X_7\)
and \(X_3\), their incidence and their classes.
Proposition~\ref{prop:shared-arrangement} transports the entire
arrangement to \(X'_7\), and Corollary~\ref{cor:formal-arrangements}
identifies the neighborhoods and completions.
\end{mainproof}

\section{Rational models and algebraic cycles}
\label{sec:rational-models}

The two middle classes on each fourfold can be distinguished on a fine
Shimura cover by the two embeddings of \(\ell\). This distinction lets
us determine the Galois action on the middle cohomology. The same PEL
description gives rational models for the three fourfolds and relates
their tautological classes in the Chow ring.

\subsection{Component reciprocity and descent}
\label{subsec:component-reciprocity}

Write \(m(g)\) for the multiplier of \(g\in G_r^{\mathrm{sim}}\) and
\(\nu(g)=(\Nrd(g),m(g))\). The abelian quotient and its reciprocity
homomorphism are
\[
 T^{\rm sim}=
 \{(d,m)\in\operatorname{Res}_{\ell/\Q}\mathbf G_m\times\mathbf G_m:
       d\bar d=m^4\},\qquad a\longmapsto(a^2,a).
\]
Indeed, the cocharacter of \S\ref{subsec:regular-pel} has determinant
weight two and multiplier weight one. By
Lemma~\ref{lem:similitude-torsor} and strong approximation for
\(\SU(B,\tau_r)\), the components of the Shimura variety at level \(K\)
are indexed by
\[
 T^{\rm sim}(\Q)^+\backslash T^{\rm sim}(\mathbf A_f)/\nu(K),
\]
where \(+\) denotes positive multiplier. A rational similitude of
multiplier \(-1\) allows us to use the domain \(D\) in this description.
The component represented by \(1\) has effective lattice the
projective image of \(G_r^{\mathrm{sim}}(\Q)^+\cap K\). We use
canonical-model reciprocity and right Hecke actions in this form
\cite[\S2.6]{DeligneShimura}.

\begin{theorem}\label{thm:rational-models}
The varieties \(X_7,X'_7,X_3\) and \(Y\) have smooth projective
models over \(\Q\), on which all their holomorphic automorphisms
are defined over \(\Q\). The two double covers \(Y\to X_7\) and
\(Y\to X'_7\) are defined over \(\Q\). These models have good
reduction over \(\Z_5\).
\end{theorem}

\begin{proof}[Proof of the descent assertions]
\emph{Levels.}
Use the similitude stabilizers of the lattices of
\S\ref{sec:arithmetic-datum}, with unit multipliers. At \(2\)
restrict the \(\OO_{B_w}^\times\) factor to residue in \(C_3\)
for \(X_7\) and \(C_5\) for \(X_3\). For \(Y\) refine the level
of \(X_7\) at the split prime \(11\) by imposing
\(d_1/m^2\equiv1\pmod{11}\), where \(d_1\) is the reduced
norm in the first split factor. In the rational intersection,
\(m=1\) and \(d=\pm1\), so this imposes exactly the determinant-one
condition defining \(Y\).

For \(X_3\) impose two conditions at \(3\). The residual action
\(\eta(g)\) on the radical line in \eqref{eq:three-hermitian-lattice}
is one, and the residue of \(\Nrd(g)/m(g)^2\) is one. In the
rational intersection, the second condition forces \(\Nrd(g)=1\).
The radical scalar is then the inverse of the determinant of
the nonsingular three-dimensional quotient. Hence the component
lattice is the image of \(\Delta_3\), with trivial scalar kernel.

\emph{Reciprocity at local units.}
A finite idele of \(\Q\) is a positive rational times a unit
idele. Thus a local unit \(u\) acts trivially on the component
if \((u^2,u)\) lies in the local level image. At \(2\), take a unit
of norm \(u\) in the unramified quadratic subfield of \(B_w\),
where its reduced norm is \(u^2\). A norm-one Teichm\"uller
unit in the quartic unramified subfield cancels its residue.
At an odd split prime prescribe determinant \(u^2\) in the first
factor. This also satisfies the condition at \(11\) for \(Y\).
At an unramified inert prime with self-dual lattice, choose a
scalar of norm \(u\) and correct its determinant by a norm-one
unit on an orthogonal unit line. At \(7\) for \(\mathbf G_3\), scale
one half of the symplectic lattice basis by \(u\). At \(7\)
for \(\mathbf G_7\), use a similitude of multiplier \(u\) on each of
the two binary blocks of the unimodular lattice. On the hyperbolic
block one scales one isotropic coordinate. On the anisotropic
block one uses multiplication by a unit of norm \(u\) from the
unramified quadratic extension. Both block determinants are \(u\).

These lifts show that the distinguished components for \(X_7\)
and \(Y\) are defined over \(\Q\). The rational unitary
representatives of \(N_7\) normalize the corresponding levels.
At \(2\) they preserve the residue subgroup, and at odd primes
they preserve the defining lattices and the determinant condition.
Their right actions on \(Y\) include its full automorphism group
and the two deck involutions of Proposition~\ref{prop:common-cover}
by Corollary~\ref{cor:automorphisms}. The two quotients, their
maps from \(Y\), and their automorphisms are therefore defined
over \(\Q\).

At \(3\) for \(X_3\), a unit \(u\equiv1\pmod3\) is the
multiplier of a scalar square-root lift whose residue is one.
Conversely, the last column of a lattice-preserving similitude
has the form \(\binom{3b}{d_0}\). Its length in the Gram form
\(\operatorname{diag}(1,1,1,3)\) is \(3m(g)\). Dividing by three
and reducing gives
\[
 \operatorname{Nm}_{\F_9/\F_3}\eta(g)=\overline{m(g)}.
\]
In particular \(\eta(g)=1\) forces \(u\equiv1\pmod3\).
A positive rational multiplier cannot remove this obstruction
for a unit idele, since it would have to be a unit at every
finite prime. The resulting quadratic reciprocity character
has conductor three. The distinguished component of \(X_3\)
is defined over \(F=\Q(\sqrt{-3})\), with its conjugate the
other component in the Galois orbit.

\emph{The descent of the component at \(3\).}
Choose a Teichm\"uller unit \(u_0\) of order eight in
\(\ell_3^\times\). Let \(\upsilon_3\) be the right translate
supported at \(3\) with value \(u_0\operatorname{diag}(-1,1,1,1)\).
Its multiplier is \(-1\) and determinant is one, so it
interchanges the two conjugate components. It normalizes the
level, and its square has multiplier and determinant one and
radical scalar \(u_0^2\) of order four. Strong approximation
realizes its residual action in \(\Lambda_3\), with trivial
dyadic character. In the projective quotient the radical
scalar is taken modulo \(\{\pm1\}\). Thus \(\upsilon_3^2\)
acts as the unique involution in the cyclic group
\(\bar\Lambda_3/\Pi_3\), namely \(t^4\) in the notation of
Proposition~\ref{prop:normalizer-quotients}.

The rational representatives of \(N_3\) normalize the level,
and their right actions commute with \(\upsilon_3\) on the
quotients. Indeed, at \(3\) the commutators have trivial
determinant and radical character. The element inducing
\(t^2\) is central in the effective group and has square \(t^4\).
Consequently \(\upsilon_3t^2\) interchanges the conjugate
components with square one, giving an \(F/\Q\) descent
datum. It commutes with the full automorphism group \(H_{24}\),
so the automorphisms descend. The tensor product of an ample
line bundle with its conjugate under this datum gives
effective projective descent.
\end{proof}

\subsection{Good reduction at five}
\label{subsec:good-reduction-five}

\begin{proof}[Proof of the good reduction assertion in Theorem~\ref{thm:rational-models}]
At \(5\) the extension \(\ell_5/\Q_5\) is unramified, \(B_5\)
is a matrix algebra over \(\ell_5\), and the chosen Hermitian
lattices are self-dual. Choose the symmetric \(b\) of
\S\ref{subsec:regular-pel} to be integral and congruent to one
at \(5\), in addition to the real positivity condition. Weak
approximation allows these two open conditions. Then the
trace pairing is perfect on the regular matrix lattice at \(5\),
and the similitude level there is hyperspecial. The fine
prime-to-five levels have smooth integral PEL models and toroidal
compactifications \cite[Theorems~1.4.1.11 and~6.4.1.1]{LanCompact}.
A torus in the boundary would give a nonzero \(B^{\rm op}\)-module
in its rational character group. Its dimension would be at least
\(32\) over \(\Q\), but the abelian scheme has dimension \(16\).
Thus the fine models are smooth and projective, and their connected
components extend over unramified integer rings by the finite \'etale
Stein factor.

Work with the union of fine integral components over the specified
coarse component, using both conjugate components for \(X_3\).
We check freeness when lowering the level. A prime-order
stabilizer of the effective level action on a special fibre
lifts to a polarized \(B\)-linear prime-to-five quasi-isogeny
preserving the indicated Tate lattices away from \(5\).
Both it and its inverse are integral there by the lattice
conditions, and at \(5\) by the prime-to-five condition.
Its positive rational multiplier is a unit everywhere,
and hence one. The ineffective rational scalars are contained
in \(\{\pm1\}\). If the stabilizer has order five, its lift has
fifth power an allowed scalar sign, as can be checked at the
fine level. Changing the sign if necessary gives
an automorphism of order five of the abelian variety. Its
action on a prime-to-five Tate module is faithful. For \(X_7\)
and \(Y\), the dyadic level has residue \(C_3\) and pro-two
kernel, so it contains no such element. For \(X_3\), use the
level at \(3\), whose multiplier-one reductive quotient has
order prime to five and whose kernel is pro-three.

For a prime-order stabilizer of order different from five,
the fixed scheme in the smooth fine model is smooth over the
trait. A fixed point on the special fibre would therefore
give one on the geometric generic fibre, contradicting
freeness there. This proves smoothness after lowering the
level for \(X_7,Y,X_3\). The order-two deck operator
\(s\iota\) extends over the hyperspecial model by prime-to-five
Hecke functoriality, and the same argument makes its action
free on the special fibre. Its quotient gives the good
reduction of \(X'_7\). All the operators used for the two
covers and the \(F/\Q\) descent have \(5\)-component in the
hyperspecial level. They extend to the integral models, as
does the descent of \(X_3\) along the unramified quadratic
extension at \(5\).

Before descent from \(F\), the degree-five \'etale cover of
\(X_3\) given by \eqref{eq:three-dyadic-cover} is realized on
the same integral models by replacing the dyadic \(C_5\)
condition by trivial residue. This changes the degree by five
and preserves the freeness just proved.
\end{proof}

\subsection{The tautological Chow ring}
\label{subsec:tautological-chow}

Flatness makes the rational Chern classes of \(V\) vanish in
cohomology. To prove the corresponding cycle relations, we use
an automorphism of order seven on an auxiliary abelian scheme.
Its two groups of eigenvalues distinguish the embeddings of
\(\ell\).

\begin{proposition}\label{prop:tautological-chow}
For \(X=X_7,X'_7,X_3\), let \(S,V,Q\) be the bundles in
\eqref{eq:tautological-sequence}, and write \(h=c_1(\det S)\),
\(e=c_2(S)\), \(f=c_2(Q)\) in \(\operatorname{CH}^*(X)_\Q\).
Then \(c(V)=1\). The subring generated by \(h,e,f\) has presentation
\[
 \Q[h,e,f]/(h^2-e-f,\,ef,\,h(e-f)).
\]
The cycle map identifies it with the even rational cohomology of \(X\).
\end{proposition}

\begin{proof}
\emph{The two summands of de Rham cohomology.}
Take a finite \'etale cover \(p:U\to X\) at fine PEL level,
using \(Y\) for \(X'_7\). We may take a principal special-unitary
level sufficiently small to kill the finite scalar characters
used in Lemma~\ref{lem:linear-lift}. Let \(E=p^*V\).
For the abelian scheme \(\mathcal A/U\) of
\S\ref{subsec:regular-pel}, the centre \(\ell\) acts by rational
endomorphisms. Its two eigensummands in relative de Rham
cohomology are \(E^{\oplus4}\) and \((E^\vee)^{\oplus4}\),
up to interchanging the labels. Indeed, left multiplication on
\(M_4(\C)\) gives four copies of the standard representation,
and the conjugate factor is its dual at multiplier one.

\emph{The order-seven action.}
Let \(\zeta\) be a primitive seventh root and put
\(I=\{1,2,4\}\), \(I'=\{3,5,6\}\). Label the roots so that
\(\eta=\zeta+\zeta^2+\zeta^4=(-1+\delta)/2\), where
\(\delta=\sqrt{-7}\). Indeed, \(\eta+\bar\eta=-1\), and the six
nonzero differences of elements of \(I\) are distinct modulo seven,
giving \(\eta\bar\eta=2\). The cubic with roots \(\zeta^r\),
\(r\in I\), is \(T^3-\eta T^2+\bar\eta T-1\).
Its companion matrix acts as a rational endomorphism of order
seven on \(\mathcal A^3/U\). The sum of the seven translates
of the integral homology lattice is a stable superlattice of
finite index. The corresponding isogeny gives an abelian scheme
\(\mathcal B/U\) with an actual automorphism \(g\) of order seven.
Its fixed scheme \(\pi:F\to U\) is finite \'etale, since \(g-1\)
is a relative isogeny. In
\(\mathcal H=H^1_{\rm dR}(\mathcal B/U)\), the eigenbundle for
\(\zeta^r\) is \(E^{\oplus4}\) for \(r\in I\) and
\((E^\vee)^{\oplus4}\) for \(r\in I'\).

\emph{The cycle calculation.}
Write \(\lambda_{-1,g}\) for the exterior class with characters
evaluated at \(g\). In the Lefschetz--Riemann--Roch formula
for \(\mathcal B\to U\) and \(\OO_{\mathcal B}\), the conormal
bundle of \(F\) is the restriction of the Hodge bundle, with
no eigenvalue one. The formula and the Hodge exact sequence
therefore give
\[
 \lambda_{-1,g}(\mathcal H)=[\pi_*\OO_F]
\]
after localizing at the character of \(g\)
\cite[Theorem~2.2]{BaumFultonQuart}. The right side has rational
Chern character equal to its rank, since the permutation bundle
of a finite \'etale map trivializes on a finite \'etale cover.
Apply the Chern character to the identity and divide by the
constant term. Its logarithm in the positive-degree Chow ideal
is zero.

For a Chern root \(x\) of \(E\), the factors from \(E\) and
\(E^\vee\), with multiplicity four omitted, give the normalized
product
\[
 \frac{\prod_{r\in I}(1-\zeta^r e^x)
            \prod_{r\in I'}(1-\zeta^r e^{-x})}
      {\prod_{r=1}^6(1-\zeta^r)}
 =F(x)^2,\qquad
 F(x)=e^{-3x/2}\frac{1-\eta e^x+\bar\eta e^{2x}-e^{3x}}{-\delta}.
\]
Indeed the complementary roots are reciprocal, and the product
of the three roots in \(I\) is one. Equivalently,
\[
 F(x)=\cosh(x/2)+\frac{\sinh(x/2)+2\sinh(3x/2)}{\delta}.
\]
The expansion
\(F(x)=1-\delta x/2+x^2/8+55x^3/(48\delta)+x^4/384
\bmod x^5\) gives
\[
 2\log F(x)=-\delta x+2x^2+\frac{8\delta}{21}x^3-\frac56x^4
 \pmod{x^5}.
\]
Each coefficient is nonzero. Summing over the Chern roots,
with multiplicity four, shows separately in codimensions one
through four that \(\operatorname{ch}_n(E)=0\). Transfer for
\(p\) and Newton's identities give \(c(V)=1\).

Now the identity \((1+h+e)(1-h+f)=1\) gives the three
relations. They reduce every monomial to a linear combination
of \(1,h,e,f,he,e^2\). Indeed, \(h(e-f)=0\) implies
\(e^2=f^2\) and \(he^2=0\), while \(ef=0\) gives \(e^3=0\).
The six remaining classes are independent after applying the
cycle map by Proposition~\ref{prop:free-cohomology}, and give
all even rational cohomology by Proposition~\ref{prop:betti}.
\end{proof}

\subsection{The Galois action in middle degree}
\label{subsec:middle-galois}

\begin{corollary}\label{cor:middle-character}
For any \(\Q\)-model \(X\) of \(X_7,X'_7,X_3\) and any
coefficient prime \(\lambda\), one has
\[
 H^4_{\rm et}(X_{\bar\Q},\Q_\lambda(2))
 \simeq \Q_\lambda\oplus\Q_\lambda(\chi_\ell),
\]
where \(\chi_\ell\) is the quadratic character of
\(\ell=\Q(\sqrt{-7})\). The prime \(7\) is bad for every such
model. At each good prime \(p\), its zeta function is
\[
 Z(X_{\F_p},T)=
 \frac{1}{(1-\chi_\ell(p)p^2T)\displaystyle\prod_{j=0}^4(1-p^jT)}.
\]
The models of Theorem~\ref{thm:rational-models} have \(756\)
points over \(\F_5\).
\end{corollary}

\begin{proof}
The line spanned by \(h^2\) is trivial after the Tate twist because
\(h=c_1(K_X)/4\). Its orthogonal complement is the line spanned by
\(e-f\). On a fine PEL cover \(p:U\to X\) the two Hodge bundles
\(W_+,W_-\) are cut out by the embeddings of \(\ell\). The
regular representation identifies them, after choosing labels, with
the pullbacks of \(S^{\oplus4}\) and \((Q^\vee)^{\oplus4}\),
up to flat scalar twists. As \(c_1(S)=c_1(Q^\vee)=h\) rationally,
\[
 p^*(e-f)=\frac14\bigl(\operatorname{ch}_2(W_-)
                         -\operatorname{ch}_2(W_+)\bigr).
\]
Take the full fine-level inverse image of the coarse component
and compare conjugate levels on common refinements. Galois permutes
the labels by \(\chi_\ell\), while the \(B\)-linear Hecke
quasi-isogenies used in descent preserve the eigenbundles and their
Chern characters. Hence the difference on the right transforms
by \(\chi_\ell\). Pullback is injective by
transfer. For \(X'_7\) one can also compare the two pullbacks to
\(Y\), on which the two sets of tautological classes coincide.

All the other even classes are powers of \(h\). Every
holomorphic automorphism is induced by \(\operatorname{Aut}(D)^0\).
It fixes the invariant representatives and acts trivially on rational
cohomology. It follows that twisting the models
does not change the Galois representation. For
\(\lambda\ne7\), ramification of \(\chi_\ell\) at \(7\) rules
out good reduction there by smooth proper base change.

At a good prime take \(\lambda\ne p\). Geometric Frobenius
acts by \(p^j\) on \(h^j\), and by \(\chi_\ell(p)p^2\) on
the untwisted primitive line. All the cohomology is even,
which gives the displayed zeta function. Since
\(\chi_\ell(5)=-1\), the point count is
\(1+5+5^3+5^4=756\).
\end{proof}

\appendix

\section{Covers with fixed dyadic level}
\label{app:tower}

A cover of \(X_7\) of degree \(d\) has Euler characteristic \(6d\).
When the congruence level changes only at odd primes, the additional
cohomology is all in the middle degree. The local reason is that a
potential degree-two contribution has no invariants at the level
used at \(2\).

\subsection{Degree profiles and the exclusion at two}
\label{subsec:fixed-level-towers}

Write \(D_2=B_w\) and put
\begin{equation}\label{eq:fixed-two-level}
 J=\{u\in\OO_{D_2}^{\times}:\bar u\in C_3
                     \subset\F_{16}^\times\}.
\end{equation}
This is the multiplier-one level of \(X_7\) at \(2\).

\begin{lemma}\label{lem:degree-profiles}
Let \(\operatorname{MW}(\sigma,s)\) be the discrete transfer of a
finite constituent at smooth PEL level as in Lemma~\ref{lem:odd-cohomology},
with \(\sigma\) cuspidal on \(\GL_m\). Its cohomological multiplicities
are, up to a common positive factor, the coefficients of the following
polynomials.
\[
 \begin{array}{c|c|c}
 s & m & \text{degree polynomial}\\ \hline
 1 & 4 & 6T^4\\
 2 & 2 & T^2+4T^4+T^6\\
 4 & 1 & 1+T^2+2T^4+T^6+T^8 .
 \end{array}
\]
\end{lemma}

\begin{proof}
For \(s=1,2,4\), respectively, \eqref{eq:pure-exponents} gives
the multisets \((0,0,0,0)\),
\((1/2,1/2,-1/2,-1/2)\) and
\((3/2,1/2,-1/2,-3/2)\). Inserting the six pair sums into
\eqref{eq:six-weights} gives the three rows. Kottwitz's
weight factorization in the proof of Lemma~\ref{lem:odd-cohomology}
supplies the common factor.
\end{proof}

\begin{lemma}\label{lem:local-two-exclusion}
Let \(\sigma_2\) be an irreducible generic unitary representation
of \(\GL_2(\Q_2)\). If the length-two Speh representation
\(\operatorname{MW}(\sigma_2,2)\) has nonzero extended
Jacquet--Langlands transfer to \(D_2^\times\), that transfer
has no \(J\)-fixed vector.
\end{lemma}

\begin{proof}
The subgroup \(J\) is normal in \(D_2^\times\), and its quotient
is \(C_5\rtimes\Z\), with a uniformizer acting on \(C_5\) by
a generator of the group of order four of automorphisms.
An irreducible representation with a \(J\)-fixed vector thus
factors through \(C_5\rtimes\Z\). If the \(C_5\)-character
is trivial it is an unramified character. Each nontrivial
\(C_5\)-character has orbit of length four. The four
eigenspaces are permuted by the uniformizer, and multiplying
each by successive fourth roots of unity gives an unramified
self-twist of order four.

If \(\sigma_2\) is a principal series, its length-two Speh
representation is induced in degree-two blocks. Its character
vanishes on the regular elliptic classes matching \(D_2^\times\),
so its transfer is zero. If \(\sigma_2\) is a twist of the
Steinberg representation, the Speh rectangle has segment
length and Speh length both two, with degree-one cuspidal
support. Its transfer is zero by
\cite[Proposition~3.7(c)]{Badulescu08}.

It remains to consider supercuspidal \(\sigma_2\).
Compatibility with the Aubert involution identifies the
transfer, up to sign, with the ordinary transfer of
\(\operatorname{St}_2(\sigma_2)\)
\cite[Theorem~2.7(d) and Proposition~3.7(b)]{Badulescu08}.
If the latter transfer were an unramified character of
\(D_2^\times\), its inverse ordinary transfer would be a
twist of \(\operatorname{St}_4\), whose cuspidal support is
different. An unramified self-twist of order four would
give \(\sigma_2\simeq\sigma_2\otimes\chi\), by the
compatibility of ordinary transfer with twists and the
cuspidal support of \(\operatorname{St}_2(\sigma_2)\).
On comparing central characters on \(\GL_2\) we obtain
\(\chi^2=1\), a contradiction.
\end{proof}

We explain why the weak lift can be chosen with the stated
local level. Let \(\pi\) be a cohomological constituent
on the multiplier-one group with \(\pi_2^J\ne0\).
In the proof of \cite[Theorem~A.5.2]{ClozelLabesse99} keep
the normalized idempotent \(e_J\) at \(2\). At this split
place, identify the second factor of the base-change group
with \(D_2^\times\) using \(x\mapsto\tau(x)^{-1}\).
The twisting involution then interchanges the two factors.
The twisted orbital integral of a product of test functions
is the orbital integral of their convolution. Since
\(e_J*e_J=e_J\), the tensor \(e_J\otimes e_J\) matches the
projector at \(J\). The other exceptional places can be
treated by small levels as in the cited proof.

Now group the terms in the Euler--Poincar\'e trace by their
characters of the base-change Hecke algebra away from the
exceptional set. By \cite[Lemma~A.5.1]{ClozelLabesse99},
all unitary terms with the chosen character have the same
parity. Their coefficient is nonzero since the chosen
constituent has \(J\)-fixed vectors. The trace identity of
\cite[Theorem~A.3.1]{ClozelLabesse99} supplies a weak lift with
nonzero twisted trace on \(e_J\otimes e_J\). In particular
its \(w\)-component has a \(J\)-fixed vector. By local
compatibility of global Jacquet--Langlands, this is the
extended transfer of the local \(\GL_4(\Q_2)\) representation.
Lemma~\ref{lem:local-two-exclusion} therefore rules out \(s=2\)
for every constituent at this level.

\subsection{Betti and Hodge numbers}

\begin{proposition}\label{prop:fixed-level-tower}
Let \(W\to X_7\) be a connected finite \'etale congruence
cover of degree \(d\) with dyadic level \(J\) as in
\eqref{eq:fixed-two-level}. Then
\[
 (b_0,\ldots,b_8)(W)=(1,0,1,0,6d-4,0,1,0,1).
\]
The only off-diagonal Hodge numbers occur in total degree
four, where
\[
 (h^{4,0},h^{3,1},h^{2,2},h^{1,3},h^{0,4})(W)
 =(d-1,d-1,2d,d-1,d-1).
\]
In particular, \(\rho(W)=1\).
\end{proposition}

\begin{proof}
Pass temporarily to a smooth PEL level covering \(W\), made
small only at odd primes and with multiplier-one level still
\(J\) at \(2\). At this place the similitude group is the
direct product \(D_2^\times\times\Q_2^\times\), and any finite
constituent of its level has \(J\)-fixed vectors in the
multiplier-one factor. The preceding argument excludes the
second row of Lemma~\ref{lem:degree-profiles}. In the first
and third rows the contributions to degrees zero and two
are equal. Thus \(b_2=b_0\) for the whole smooth PEL
variety. Every connected component already has a nonzero
polarization class, so each has \(b_2=1\). Pullback to the
cover shows that \(b_2(W)=1\).

Odd cohomology vanishes by Lemma~\ref{lem:odd-cohomology},
duality gives \(b_6=1\), and the Euler characteristic
\(6d\) determines \(b_4\). Outside degree four, the remaining
classes are of type \((p,p)\). Hirzebruch proportionality gives
\[
 \bigl(\chi(W,\Omega_W^p)\bigr)_{p=0}^4=d(1,-1,2,-1,1).
\]
The entries for \(p=0,1,2\) yield
\(1+h^{0,4}=d\), \(-1-h^{1,3}=-d\), and \(h^{2,2}=2d\).
Hodge symmetry gives the middle row. Finally the polarization
and \(b_2=1\) give the Picard number.
\end{proof}

\begin{corollary}\label{cor:common-cover-cohomology}
The common double cover \(Y\) has Betti numbers
\((1,0,1,0,8,0,1,0,1)\) and middle Hodge numbers \((1,1,4,1,1)\).
\end{corollary}

\begin{proof}
The extra determinant condition defining \(Y\to X_7\) can be
imposed at \(11\), as in the proof of
Theorem~\ref{thm:rational-models}. At \(2\) the level remains
\(J\). Apply Proposition~\ref{prop:fixed-level-tower} with \(d=2\).
\end{proof}

\section*{Acknowledgments}
I used OpenAI's ChatGPT to explore mathematical arguments and
prepare the manuscript, and Anthropic's Claude to review the
manuscript and check selected calculations. I take responsibility
for the mathematical content and the final text.

\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}

\end{document}